\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.28in,textheight=9.14in,
  headsep=15pt,headheight=14pt,footskip=22pt,centering]{geometry}
\usepackage{xcolor}
\definecolor{link}{RGB}{22,60,96}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  bookmarksnumbered=true,pdftitle={Universal tensor squares of self-conjugate partitions}]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{conjecture}{Conjecture}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\sym}{\mathfrak S}
\newcommand{\E}{\mathrm e}
\newcommand{\CT}{\mathop{\rm CT}\nolimits}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\cH}{\mathcal H}
\newcommand{\cE}{\mathcal E}

\title[Universal tensor squares]{Universal tensor squares of\\ self-conjugate partitions}
\date{December 23, 2026}
\author{Greta Panova}
\thanks{University of Southern California, \texttt{gpanova@usc.edu} }
\subjclass[2020]{05E10, 20C30, 05A17}
\keywords{Kronecker coefficients, tensor square conjecture, self-conjugate partitions,
Schur functions, symmetric group characters}
\begin{document}

\begin{abstract}
We prove that, for every fixed $C$ and all sufficiently large $n$,
the tensor square of every self-conjugate partition $\lambda\vdash n$
with $\lambda_1\le C\sqrt n$ contains all irreducible representations
of the symmetric group, with the sole exception of $\lambda$ being a square shape.
When $\lambda$ is a square shape we determine exactly the twelve missing constituents.
This proves an asymptotic form of a conjecture of Zhao.
Let $k_*(n)$ be the least integer $k\ge1$ for which this holds
for all self-conjugate nonsquares of Durfee size at least $k$. We show that
$\sqrt n-k_*(n)$ tends to infinity and is less than $2n^{1/4}$.
In particular, $k_*(n)\sim\sqrt n$.  This proves a conjecture of Bessenrodt and Panova from 2020. We also disprove a conjecture
of Puentes on the sufficiency of the hook-excess inequality.
A key ingredient in the proof of universality is a positivity criterion
for Kronecker coefficients in terms of the product of the three
largest hook lengths, proving a conjecture of Nwabuisi.
\end{abstract}
\maketitle
\markboth{UNIVERSAL TENSOR SQUARES}{UNIVERSAL TENSOR SQUARES OF SELF-CONJUGATE PARTITIONS}

\section{Introduction}

Which irreducible representations of $\sym_n$ appear as constituents of the tensor product of two other irreducible. In general this amounts to determining when a Kronecker coefficient $g(\lambda,\mu,\nu)>0$, which is an ${\mathsf{NP}}$-hard problem. But what happens when $\mu=\lambda$? A central problem in algebraic combinatorics was the Saxl conjecture (now theorem), stated in~\cite{PPV}, which claimed that every irreducible representation is a constituent of the tensor square of the staircase partition. In order to prove such a claim, an approach was to try to generalize this first and find further patterns. 
 Pak, Panova and Vallejo conjectured
that every irreducible representation of $\sym_{m^2-1}$ occurs in the
tensor square of the \emph{chopped square} $(m^{m-1},m-1)$
\cite[Conjecture~3.1]{PPV}. We show that for large $m$
the deletion of just one box of the square shape $(m^m)$ takes us from exactly twelve missing
constituents to none. In fact, the same conclusion holds for a much
larger family of self-conjugate diagrams as later conjectured by Bessenrodt-Panova.

How much of the square must one keep? One way to make this
question precise is to fix the size of the Durfee square and allow
an arbitrary self-conjugate diagram around it. We show that even
a Durfee square containing $n-o(n)$ cells need not suffice. In our
examples, all the remaining cells lie in the first row and column,
and a missing constituent is an almost rectangular partition with
about $n^{1/4}$ rows.

\subsection{The Saxl conjecture}
For $\lambda,\rho,\mu\vdash n$, let $g(\lambda,\rho,\mu)$ be the
multiplicity of the irreducible representation $[\mu]$ of $\sym_n$
in $[\lambda]\otimes[\rho]$. Following \cite{PPV}, put
\[
       \Phi(\lambda)=\{\mu\vdash n:g(\lambda,\lambda,\mu)>0\},
       \qquad \mathcal P_n=\{\mu:\mu\vdash n\}.
\]
We say that $\lambda$ has a \emph{universal tensor square} if
$\Phi(\lambda)=\mathcal P_n$.

The question of finding one irreducible character whose square contains
all irreducible characters arose in the study of finite simple groups.
Heide, Saxl, Tiep and Zalesski proved that the Steinberg character
has this property for simple groups of Lie type outside one family
of unitary groups, and proposed an analogous question for alternating
groups \cite[Theorem~1.2 and Remark~1.3]{HSTZ}. The symmetric group
version, the \emph{tensor square conjecture}, asks for such a partition
of each $n\ge3$ other than $4$ and $9$ \cite[Conjecture~1.1]{PPV}.

As recorded in \cite[Conjecture~1.2 and footnote~2]{PPV}, in a talk
at the UCLA Combinatorics Seminar on March 20, 2012, Jan Saxl suggested
a particular answer in triangular degrees. For the staircase
$\rho_m=(m,m-1,\ldots,1)$ he conjectured that
\[
              \Phi(\rho_m)=\mathcal P_{\binom{m+1}{2}}
                    \qquad (m\ge1).
\]
An important feature of the approach in \cite{PPV} is that it applies
to any self-conjugate $\lambda$. Let $\widehat\lambda$ be the partition
formed by the hook lengths along its main diagonal. Pak, Panova and
Vallejo showed that $\chi^\mu(\widehat\lambda)\ne0$ implies
$\mu\in\Phi(\lambda)$, and proved that all hooks and two-row shapes
occur for sufficiently large staircases \cite[Lemma~1.3 and Theorem~1.4]{PPV}.
The character criterion was strengthened to
\[
             g(\lambda,\lambda,\mu)\ \ge\
                  \big|\chi^\mu(\widehat\lambda)\big|
                       \qquad(\lambda=\lambda')
\]
in \cite[Theorem~1.1]{PP}. For the staircase the principal hooks
are $2m-1,2m-5,\ldots$, an arithmetic progression of difference four.
This is the source of the connection in \cite{PPV} with partitions
into distinct parts from an arithmetic progression.

Ikenmeyer proved the Saxl conjecture for constituents comparable with
$\rho_m$ in dominance order \cite{Ike}. Bessenrodt and Li proved it
for double and triple hooks, respectively \cite{Bes,Li}. Luo and
Sellke showed that $\Phi(\rho_m)$ has probability tending to one
under both the uniform and Plancherel measures, and obtained full
support for the fourth tensor power for large $m$ \cite{LS}. Harman
and Ryba proved the corresponding statement for the tensor cube for
every $m$ \cite{HR}.

In September 2026 the Saxl and tensor square conjectures were
resolved in the OpenAI manuscripts \cite{Saxl,Universal}. The first constructs a single
vector in the staircase square whose translates span a module
containing every irreducible. The second uses this stronger statement
to construct a universal tensor square in every degree other than
$2,4,9$. See also Slonim's exposition in terms of tabloids \cite{Slonim}.
Our question is which other partitions of the same integer have this
property.

\subsection{The Bessenrodt--Panova conjecture}
There are two immediate restrictions on $\lambda$. The sign
representation occurs precisely when $\lambda=\lambda'$, and the
multiplicity of $[n-1,1]$ is one less than the number of distinct
parts of $\lambda$, see \eqref{corners}. Thus among self-conjugate
partitions of $n>1$ the squares must be excluded.

Let $d(\lambda)=\max\{i:\lambda_i\ge i\}$ be the side of the Durfee
square. In 2020 Bessenrodt and Panova proposed the following
generalization of the Saxl conjecture, see
\cite[Conjecture~5.5]{PanovaEarlier}, \cite[Conjecture~5.6]{Panova}
and \cite[Conjecture~1.3]{Zhao}.

\begin{conjecture}[Bessenrodt--Panova]
For every $n$ there exists $k(n)$ such that if $\lambda=\lambda'\vdash n$
is not a square and $d(\lambda)>k(n)$, then $\Phi(\lambda)=\mathcal P_n$.
\end{conjecture}

The size of $k(n)$ is essential here. Since $d(\lambda)\le\sqrt n$,
taking $k(n)=\lfloor\sqrt n\rfloor$ would leave almost no partitions to test.
We obtain a threshold separated from $\sqrt n$ by a quantity
tending to infinity, and show that no fixed fraction of $\sqrt n$
smaller than one will do.

There is a second question. How much of $\mathcal P_n$ is missing
when $\lambda$ is a square? Write $\tau[n]=(n-|\tau|,\tau)$ whenever
this is a partition, and set
\begin{equation}\label{excl}
 \cE=\{(1),(1^2),(1^4),(1^6),(2,1),(3,1)\},
 \qquad
 \cE_n=\{\tau[n],(\tau[n])':\tau\in\cE\}.
\end{equation}
The six tails in $\cE$ occur already in the classification of the
zeros of the stable rectangular Kronecker coefficients~\cite[Corollary~5.1]{IP}. The following conjecture concerns
all partitions of $m^2$, including those with neither a long first
row nor a long first column.

\begin{conjecture}[Zhao, {\cite[Conjecture~1.5]{ZhaoArXiv}}]
For $m\ge7$ we have
$\mathcal P_{m^2}\smallsetminus\Phi((m^m))=\cE_{m^2}$.
\end{conjecture}
 
 In the published
version \cite[Conjecture~1.7]{Zhao} the assertion is restricted to
$\mu$ with $d(\mu)\le3$. Zhao proved results for partitions of
length at most three and for near-hooks \cite[Theorems~1.5 and~1.6]{Zhao}.

There are also results when the first row is long. For example,
let $\mu=\tau[m^2]$ with $\tau\notin\cE$. By
\cite[Theorem~1.10(b)]{IP}, we have $\mu\in\Phi((m^m))$ if
$\ell(\mu)\le r^2$, $|\tau|\le rm$ and $m>3r^4$, for an integer
$r\ge3$. Thus the previously known range extends beyond
$|\tau|\le m$ under a restriction on the number of rows. The
question for the square is whether there are any further zeros
when both restrictions are dropped.

\subsection{Main results}
We give a single description of the support for self-conjugate
partitions whose longest row is at most a constant times their
Durfee size.

\begin{theorem}\label{main}
For every fixed $C\ge1$ there exists $n_0(C)$ such that for all
$n\ge n_0(C)$, all $\lambda=\lambda'\vdash n$ with
$\lambda_1\le C d(\lambda)$, and every $\mu\vdash n$,
\[
 g(\lambda,\lambda,\mu)=0
 \quad\Longleftrightarrow\quad
 \lambda\ \text{is a square and }\ \mu\in\cE_n .
\]
\end{theorem}

For $\lambda=\lambda'$ and $d=d(\lambda)$ we have
\begin{equation}\label{area}
 d^2\le n=d^2+2\sum_{i=1}^d(\lambda_i-d)\le 2d\lambda_1 .
\end{equation}
Consequently, up to changing $C$, the hypothesis is equivalent to
$\lambda_1\le C\sqrt n$. In particular the theorem applies to
every family of balanced self-conjugate partitions. For the square
it proves Zhao's conjecture for all sufficiently large $m$. The
argument does not give the proposed starting value $m=7$.
The six stable zeros and their conjugates were known. The new
assertion is that these exhaust the missing constituents.

\begin{corollary}\label{bp}
There is an integer function $k(n)$ with $\sqrt n-k(n)\to\infty$
such that every nonsquare $\lambda=\lambda'\vdash n$ with
$d(\lambda)\ge k(n)$ has universal tensor square. In particular,
for every fixed $A>0$ the conclusion holds for all sufficiently
large $n$ if $d(\lambda)\ge\sqrt n-A$.
\end{corollary}

\begin{proof}
By \eqref{area}, if $d\ge\sqrt n-A$ then
$\lambda_1-d\le(n-d^2)/2\le A\sqrt n$.
For $n\ge4A^2$ this gives $\lambda_1\le(1+2A)d$, so the last
assertion follows from Theorem~\ref{main}. For integers $A\ge1$
choose strictly increasing cutoffs $N_A\ge4A^2$ for this assertion.
For $n\ge N_1$ put
\[
 a(n)=\max\{A:N_A\le n\},\qquad k(n)=\lceil\sqrt n-a(n)\rceil .
\]
Then $\sqrt n-k(n)\ge a(n)-1\to\infty$. For $n<N_1$ take
$k(n)=\lfloor\sqrt n\rfloor+1$. The strict inequality in the
conjecture corresponds to using $k(n)-1$.
\end{proof}

For example, choose $d\equiv n\pmod2$ in $[\sqrt n-2,\sqrt n)$.
Place any diagram of size $(n-d^2)/2$ with at most $d$ rows to the
right of $(d^d)$ and its transpose below. For all sufficiently large
$n$ every partition obtained this way has a universal tensor square.

\begin{corollary}\label{caret}
The chopped squares and the caret shapes of
\cite[Conjectures~3.1 and~3.2]{PPV} have universal tensor squares
for all sufficiently large orders.
\end{corollary}

\begin{proof}
The chopped square $\eta_m=(m^{m-1},m-1)$ has Durfee size $m-1$.
The caret
\[
 \gamma_m=(3m-1,3m-3,\ldots,m+1,m,(m-1)^2,(m-2)^2,\ldots,1^2)
\]
has Durfee size $m$. Both are self-conjugate nonsquares for $m\ge2$,
and in both cases the first part is at most three times the Durfee size.
\end{proof}

For both families Li proved the assertion for all hook targets
\cite[Propositions~4.23 and~4.24]{Li}. For targets of Durfee
size two, Li reduced the problem to a finite number of cases
\cite[Propositions~4.28 and~4.32]{Li}.

We also obtain a positivity result for three arbitrary partitions.
Denote by $H(\lambda)=\lambda_1+\ell(\lambda)-1$ the largest hook
length of $\lambda$.

\begin{theorem}\label{geom}
Let $\lambda,\mu,\nu\vdash n>0$. Then
\[
 H(\lambda)H(\mu)H(\nu)\le 2^{-128}n^2
       \quad\Longrightarrow\quad g(\lambda,\mu,\nu)>0 .
\]
\end{theorem}

Write $L_\lambda=\max\{\lambda_1,\ell(\lambda)\}$. Nwabuisi obtained
positivity and a counting rule when $L_\lambda L_\mu L_\nu$ is at
most a sufficiently small constant times $n^{5/3}$
\cite[Theorem~1.2]{Nwa}. This includes all triples of balanced
partitions for large $n$. Since $H(\lambda)\le2L_\lambda$,
Theorem~\ref{geom} proves the positivity conjecture
\cite[Conjecture~8.1]{Nwa} with constant $2^{-131}$. For comparison,
Slonim \cite[Theorem~1.1]{Large} proved the asymptotic formula
$g(\lambda,\mu,\nu)\sim f^\lambda f^\mu f^\nu/n!$ when all three
dimensions are at least $\sqrt{n!}\exp(-A\sqrt n)$ for fixed $A$.
See also \cite{Rate} for the probability of vanishing for three
independent uniform partitions.

For balanced $\lambda$, the change of exponent from $5/3$ to $2$
enlarges the range of $H(\mu)$ for which we obtain $\mu\in\Phi(\lambda)$
from a small multiple of $n^{2/3}$ to a small multiple of $n$.

We turn to the size of the threshold in the Bessenrodt--Panova
conjecture. Let $k_*(n)$ be the least positive integer $k$ such
that every self-conjugate nonsquare $\lambda\vdash n$ with
$d(\lambda)\ge k$ has a universal tensor square. For $a\ge1$, put
\[
 \epsilon_a(\mu)=\sum_{i>a}(\mu_i-a)_+,\qquad
 R(n)=\max_{\mu\vdash n}\epsilon_2(\mu),\qquad x_+=\max\{x,0\}.
\]
Thus $\epsilon_a(\mu)$ counts the cells outside the first $a$ rows
and columns of $\mu$. In particular, $\epsilon_1(\lambda)=n-H(\lambda)$.
Puentes proved that $\mu\in\Phi(\lambda)$ implies
$\epsilon_2(\mu)\le2\epsilon_1(\lambda)$, and deduced the necessary
condition $2\epsilon_1(\lambda)\ge R(n)$ for universality
\cite[Theorem~1.1 and Corollary~1.3]{Hook}. He conjectured the
converse for self-conjugate nonsquares \cite[Conjecture~10.1]{Hook}.

For balanced $\lambda$, we have $2\epsilon_1(\lambda)=2n-O(\sqrt n)>n$
for large $n$. Thus Theorem~\ref{main} proves this case of the
conjecture. In general the conjecture is false, even when the
Durfee square occupies a proportion of the diagram tending to one.

\begin{theorem}\label{durfeethm}
For every $n\ge256$ we have
\[
       \sqrt n-2n^{1/4}< k_*(n)\le \lfloor\sqrt n\rfloor+1 .
\]
In particular, $k_*(n)\sim\sqrt n$. For every $n\ge4096$ there is
a self-conjugate nonsquare $\lambda\vdash n$ with
$2\epsilon_1(\lambda)>n$ and $\Phi(\lambda)\ne\mathcal P_n$.
\end{theorem}

The proof is independent of the positivity results. We use the
first-row theorem of Dvir and Clausen--Meier \cite{Dvir,CM} and
optimize the resulting inequality over both the source and the
target (Proposition~\ref{optimalinter}).

\subsection{Idea of the proof}
We single out two ingredients which appear to be new in this
generality. The first is a zero-free region for Schur functions
in the power sums (Theorem~\ref{schurzero}). We eliminate the
columns of the Jacobi--Trudi determinant, controlling the divided
differences of successive ratios throughout the elimination.
This gives bounds on the logarithmic derivatives uniform in the
number and lengths of the cycles. A translation in the character
formula then cancels the one-element blocks in the expansion of
these derivatives, giving Theorem~\ref{geom}
(Sections~\ref{zerofree} and~\ref{geomsec}).

If $\mu$ is missing from the square of a balanced self-conjugate
$\lambda$, Theorem~\ref{geom} forces $\mu$ to have a row or column
of length proportional to $n$. Several rows may have this length. We are
thus led to rectangles of fixed height with bounded changes. In
height one we extend Manivel's calculation to unequal parts and
obtain a multiplicity bound for nonsquares
(Section~\ref{sec:longrow}). In larger heights we use the second
ingredient, a simultaneous lifting lemma allowing bounded changes
to both rectangles (Lemma~\ref{lift}). Its proof combines a
polytabloid construction with the canonical Foulkes--Howe map.

Finally, we delete matching rows and columns of $\lambda$, keeping
it self-conjugate. The semigroup property allows us to subtract a
rectangle from either $\mu$ or $\mu'$ at each step. Arranging the
sizes of successive deletions in an arithmetic progression allows
us to leave a bounded remainder even when every individual size
tends to infinity (Sections~\ref{reduction} and~\ref{finish}).

For Theorem~\ref{durfeethm}, extend the first row and column of a
$d\times d$ square equally. A target with $j\le d$ parts differing
by at most one meets this diagram in at most $\lceil n/j\rceil+(j-1)d$ cells.
Taking $j$ close to $\sqrt{n/d}$ gives the bound in
Section~\ref{threshold}.

\subsection*{AI disclosure} This paper emerged from many ``conversations'' between the human author, supplying directions and ideas, and Astra 6.3 expounding on the technical side. The paper has been written under close human suppervision and independently verified. A fully human version with expanded background, conceptualized and simplified proofs will be written by Chris Chang, Chenchen Zhao and the current author and posted on \texttt{arXiv}. 

\subsection*{Acknowledgements} The author has been partially supported by NSF DMS and CCF grants. 

\section{Background}\label{background}

\subsection{Partitions and characters}
We use English notation for Young diagrams. A partition
$\lambda=(\lambda_1,\ldots,\lambda_\ell)$ of $n$ has weakly decreasing
positive parts of sum $|\lambda|=n$. We write $\ell(\lambda)=\ell$,
append zero parts when convenient, and denote by $\lambda'$ the
conjugate partition, so $\lambda'_j=\#\{i:\lambda_i\ge j\}$.
The hook at $(i,j)\in\lambda$ has length
$\lambda_i-j+\lambda'_j-i+1$. Thus $H(\lambda)$ is the hook
length at $(1,1)$, and $d(\lambda)$ counts the diagonal cells.
We write $(a^b)$ for the rectangle with $b$ rows of length $a$.
A family of partitions is called \emph{balanced} if
$\max\{\lambda_1,\ell(\lambda)\}=O(\sqrt{|\lambda|})$.

We work over $\mathbb C$. Let $[\lambda]$ denote the Specht module
of shape $\lambda$, $\chi^\lambda$ its irreducible character, and
$f^\lambda=\chi^\lambda(1^n)$ its dimension. The group $\sym_n$
acts diagonally on a tensor product. The \emph{Kronecker coefficients}
are the nonnegative integers defined by
\[
 [\lambda]\otimes[\rho]\simeq
 \bigoplus_{\mu\vdash n}[\mu]^{\oplus g(\lambda,\rho,\mu)} .
\]
A cycle type $\alpha=(1^{m_1}2^{m_2}\cdots)$ has centralizer order
$z_\alpha=\prod_{i\ge1}i^{m_i}m_i!$. By character orthogonality,
\begin{equation}\label{charsum}
\begin{aligned}
 g(\lambda,\rho,\mu)
 &=\frac1{n!}\sum_{\pi\in\sym_n}
      \chi^\lambda(\pi)\chi^\rho(\pi)\chi^\mu(\pi)\\
 &=\sum_{\alpha\vdash n}
       \frac{\chi^\lambda(\alpha)\chi^\rho(\alpha)\chi^\mu(\alpha)}
            {z_\alpha}.
\end{aligned}
\end{equation}
Indeed the character of a tensor product is the pointwise product,
and the characters of $\sym_n$ are real. We will also use the column
orthogonality relation
$\sum_{\lambda\vdash n}\chi^\lambda(\alpha)\chi^\lambda(\beta)
=\mathbf 1_{\alpha=\beta}z_\alpha$.

It follows that $g$ is symmetric in its three indices. Since
$[\lambda']\simeq[\lambda]\otimes\sgn$, conjugating any two indices
leaves $g$ unchanged. In particular,
\begin{equation}\label{twist}
 g(\lambda,\rho,(n))=\mathbf 1_{\lambda=\rho},\qquad
 g(\lambda,\rho,(1^n))=\mathbf 1_{\lambda'=\rho},\qquad
 \Phi(\lambda)'=\Phi(\lambda)\quad\text{if }\lambda=\lambda',
\end{equation}
where the prime on a set means conjugation of all its elements.
We refer to \cite{Sag} for further background on $\sym_n$.

\subsection{Symmetric functions}
We follow \cite[Ch.~I]{Mac}. Let $h_i,e_i,p_i,s_\lambda$ denote
the complete homogeneous, elementary, power sum and Schur symmetric
functions. Write $p_\alpha=\prod_i p_i^{m_i}$ and let
$\langle\ ,\ \rangle$ be the Hall scalar product, for which the Schur
functions are orthonormal and
$\langle p_\alpha,p_\beta\rangle=\mathbf 1_{\alpha=\beta}z_\alpha$.
We use $[s_\lambda]F$ for $\langle F,s_\lambda\rangle$.
The Frobenius character formula and the internal product are
\begin{equation}\label{frob}
 s_\lambda=\sum_{\alpha\vdash n}\frac{\chi^\lambda(\alpha)}{z_\alpha}
                      p_\alpha,\qquad
 p_\alpha*p_\beta=\mathbf 1_{\alpha=\beta}z_\alpha p_\alpha .
\end{equation}
In particular $f^\lambda=[s_\lambda]p_1^n$. For alphabets $X,Y$,
put $p_i[X+Y]=p_i[X]+p_i[Y]$ and $p_i[XY]=p_i[X]p_i[Y]$.
By \eqref{charsum} and \eqref{frob},
\begin{equation}\label{kronschur}
 g(\lambda,\rho,\mu)
   =[s_\mu](s_\lambda*s_\rho)
   =[s_\lambda[X]s_\rho[Y]]\,s_\mu[XY].
\end{equation}
In a formal difference $X-Y$ one subtracts the power sums.
A one-letter alphabet $t$ has $p_i[t]=t^i$.
When the alphabets are finite, terms with too many rows vanish.

We use the Cauchy and Jacobi--Trudi identities in the forms
\begin{align}
 \cH[X]&:=\sum_{k\ge0}h_k[X]
       =\exp\!\left(\sum_{i\ge1}p_i[X]/i\right),
 &\cH[XY]&=\sum_\theta s_\theta[X]s_\theta[Y],
       \label{cauchy}\\
 s_\lambda&=\det(h_{\lambda_i-i+j})_{i,j=1}^{\ell(\lambda)},
 &h_0&=1,\quad h_k=0\quad(k<0).
       \label{JT}
\end{align}
Identities between series are understood degree by degree. The
Littlewood--Richardson coefficients $c^\lambda_{\alpha,\beta}$
are given by either of
\begin{equation}\label{LR}
 s_\alpha s_\beta=\sum_\lambda c^\lambda_{\alpha,\beta}s_\lambda,
 \qquad
 s_\lambda[X+Y]=\sum_{\alpha,\beta}c^\lambda_{\alpha,\beta}
                        s_\alpha[X]s_\beta[Y].
\end{equation}
They are nonnegative integers. The coefficient of $s_\alpha[X]$ in
the second formula is $s_{\lambda/\alpha}[Y]$. By the Pieri rule,
multiplication by $h_k$ adds $k$ cells, no two in the same column,
in all possible ways. Multiplication by $e_k$ adds $k$ cells,
no two in the same row. The involution $\omega$ takes $s_\lambda$
to $s_{\lambda'}$ and $p_i$ to $(-1)^{i-1}p_i$.

For a positive integer $x$, write $s_\lambda(1^x)$ for the value on
$x$ letters equal to one. We use the hook-content formula \cite[Ch.~I]{Mac}
\begin{equation}\label{hookcontent}
 s_\lambda(1^x)=\prod_{(i,j)\in\lambda}
      \frac{x+j-i}{\lambda_i-j+\lambda'_j-i+1}.
\end{equation}

To see the obstruction to universality mentioned in the introduction,
recall that $s_{(n-1,1)}=h_{n-1}h_1-h_n$. In degree $n$,
$(h_{n-1}h_1)*F=p_1\partial F/\partial p_1$, as both operators
multiply $p_\alpha$ by $m_1$. Since the adjoint $p_1^\perp$ of
multiplication by $p_1$ is $\partial/\partial p_1$, Pieri gives
\begin{equation}\label{corners}
\begin{aligned}
 g(\lambda,\lambda,(n-1,1))
   &=\langle p_1^\perp s_\lambda,p_1^\perp s_\lambda\rangle-1\\
   &=\#\{i:\lambda_i>\lambda_{i+1}\}-1\qquad(n\ge2).
\end{aligned}
\end{equation}
Here each removable corner gives a different Schur function in
$p_1^\perp s_\lambda$.

\subsection{Schur Laurent polynomials}\label{laurent}
For $U=(u_1,\ldots,u_r)$ put $U^{-1}=(u_1^{-1},\ldots,u_r^{-1})$.
The alternant formula
\[
       s_\eta[U]=
       \frac{\det(u_i^{\eta_j+r-j})_{i,j=1}^r}
            {\det(u_i^{r-j})_{i,j=1}^r}
\]
extends the Schur basis to symmetric Laurent polynomials, with
$\eta$ ranging over weakly decreasing integer $r$-tuples. In particular
\[
 s_{\eta+(a^r)}[U]=(u_1\cdots u_r)^a s_\eta[U],
 \qquad s_\eta[U^{-1}]=s_{(-\eta_r,\ldots,-\eta_1)}[U].
\]
We write $F\succeq G$ if $F-G$ has nonnegative coefficients in this
basis. Products preserve positivity by shifting the two indices to
partitions and using \eqref{LR}.

Denote the coefficient of $s_{(0^r)}$ by $[1]_U$. To distinguish it
from the ordinary constant term $\CT_U$, observe that
\begin{equation}\label{laurentscalar}
 [1]_U F=\frac{1}{r!}\CT_U\!
   \left(F\prod_{i\ne j}(1-u_i/u_j)\right),
 \qquad
 [1]_U s_\eta[U]s_\theta[U^{-1}]=\mathbf 1_{\eta=\theta}.
\end{equation}
Indeed the two alternant denominators cancel the product inside
the constant term. The strictly decreasing exponent lists in the
numerators must agree for a term to survive, giving $r!$ equal
contributions when $\eta=\theta$. Taking $\theta=0$ proves the
first formula by linearity.

\subsection{The semigroup property}\label{semi}
For partitions $\alpha,\beta$ denote by $\alpha+\beta$ the componentwise
sum, and by $\alpha\cup\beta$ the partition obtained by rearranging
all their parts in weakly decreasing order. Thus
$(\alpha\cup\beta)'=\alpha'+\beta'$. Call a triple \emph{positive}
if its Kronecker coefficient is positive. We use the following monotone form of the semigroup
property without proof, see \cite[p.~3 of the
preprint]{Manivel}. For any two positive triples,
\begin{equation}\label{semigroup}
 g(\lambda+\alpha,\rho+\beta,\mu+\gamma)\ge
     \max\{g(\lambda,\rho,\mu),g(\alpha,\beta,\gamma)\}.
\end{equation}
Conjugating the first two entries of both triples and conjugating
back gives the same bound for
$g(\lambda\cup\alpha,\rho\cup\beta,\mu+\gamma)$.
Thus we can combine groups of rows or groups of columns in both
copies of the source partition while adding the targets
componentwise. In particular, if a smaller self-conjugate diagram
is obtained by deleting matching rows and columns, we may restore
the columns first and then the rows. We will supply the required
positive triples for these two operations in Section~\ref{reduction}.

\subsection{Polarization and polytabloids}\label{poly}
A polynomial $P(z)$ homogeneous of degree $h$ in a vector $z$ has a
unique symmetric multilinear polarization
\[
 \widetilde P(z^{(1)},\ldots,z^{(h)})=
 \frac{1}{h!}[t_1\cdots t_h]\,
 P\big(t_1z^{(1)}+\cdots+t_hz^{(h)}\big).
\]
In particular $\widetilde P(z,\ldots,z)=P(z)$. On a product of
linear forms this amounts to averaging the assignments of the $h$
vectors to the $h$ factors. For several variables we polarize each
separately.

Number the cells of $\lambda$ bijectively with $1,\ldots,n$ to
obtain a tableau $t$. Write $R_t,C_t$ for the subgroups permuting
the entries within the rows and columns, respectively. A row
tabloid $\{t\}$ records the sets of entries in the individual rows.
In the permutation module on row tabloids, the translates of
the polytabloid
\[
                e_t=\sum_{c\in C_t}\sgn(c)\{ct\}
\]
span a copy of $[\lambda]$. Here is the form of this observation
from \cite[Lemma~2.1]{Saxl} that we need.

Assign a vector $z^{(p)}$ of length $N\ge\ell(\lambda)$ to each
position $p$. Send a tabloid to the multilinear monomial obtained by
taking coordinate $i$ of $z^{(p)}$ whenever $p$ belongs to row $i$.
Distinct tabloids give distinct monomials and the map commutes with
permutations of positions. Under this map $e_t$ becomes a product of
determinants, one per column. A column $(p_1,\ldots,p_s)$ gives the
\emph{bracket}
\begin{equation}\label{bracket}
 [z^{(p_1)},\ldots,z^{(p_s)}]_s
             =\det\big(z^{(p_b)}_a\big)_{a,b=1}^s.
\end{equation}
Thus all products on disjoint slots using every position once, with
bracket sizes $\lambda'_1,\lambda'_2,\ldots$, span one copy of
$[\lambda]$. We say such a product has shape $\lambda$, and keep
this terminology after some of its variables are identified.

For the passage from columns to rows we need the following
consequence of the quadratic bound on the canonical Foulkes--Howe
map. The fact that it is the \emph{multiplication} map that is
surjective is important for our application.

\begin{lemma}\label{alt:foulkes}
Let $R,N,h\ge1$ with $h\ge R(R-1)$. Every polynomial in $R$
vectors of length $N$, symmetric in the vectors and homogeneous
of degree $h$ in each, is a linear combination of products
\begin{equation}\label{foulkesproduct}
                  \prod_{a=1}^h\prod_{i=1}^R L_a(z_i)
\end{equation}
where $L_1,\ldots,L_h$ are linear forms.
\end{lemma}
\begin{proof}
For $R=1$ use monomials. Otherwise let $V$ be the space of linear forms.
The map in \cite[Theorem~1 and Eq.~(2)]{Foulkes} is surjective for
$a=R$, $b=h$, in every finite dimension. It is the multiplication map
\[
 \operatorname{Sym}^h(\operatorname{Sym}^R V)
       \longrightarrow\operatorname{Sym}^R(\operatorname{Sym}^h V),
\]
using averaging to identify the target with the stated polynomials.
Pure powers $L^R$ span $\operatorname{Sym}^R V$ by polarization,
and each corresponds to $\prod_i L(z_i)$ under averaging.
Multiplying $h$ such polynomials gives \eqref{foulkesproduct}.
\end{proof}

\subsection{Logarithmic derivatives}\label{logbackground}
We record the two elementary facts about power series used in the
character estimates. Let $F(0)=1$, $K=\log F$, and let
$\partial_j$ denote differentiation in $x_j$. For a list
$j_1,\ldots,j_k$ set $\partial_B=\prod_{a\in B}\partial_{j_a}$.
If $\Pi_k$ is the set of set partitions of $\{1,\ldots,k\}$, then
\begin{equation}\label{moment}
          (\partial_{j_1}\cdots\partial_{j_k} F)(0)
          =\sum_{\pi\in\Pi_k}\prod_{B\in\pi}(\partial_B K)(0).
\end{equation}
Indeed, apply the product rule to $\sum_{l\ge0}K^l/l!$.
Each factor must receive a derivative since $K(0)=0$, and $l!$
counts the orders of the nonempty blocks. Positions in the list
are distinguished even when the corresponding variables coincide.
Thus the logarithmic derivatives are determined recursively by
those of $F$. We also use translation by the exponential of a
derivative, $\exp(\sum_j z_j\partial_j)F(x)=F(x+z)$, which is
Taylor's formula.

For a series $P(x)=\sum_\alpha c_\alpha x^\alpha$ the norm
$\sum_\alpha |c_\alpha|r^\alpha$, with vector of radii $r$, is
submultiplicative whenever finite. For a function analytic on a
neighborhood of the closed polydisk, Cauchy's coefficient estimate
gives $|c_\alpha|r^\alpha\le\max_{|x_i|=r_i}|P(x)|$.

\section{A zero-free region for Schur functions}\label{zerofree}

The next estimate will be used to bound logarithmic derivatives in Section~\ref{geomsec}.
The difficulty is to control a Jacobi--Trudi determinant whose
order increases with the size of the partition. Simply estimating
its entries near $p_1=1$, $p_j=0$ for $j\ge2$ would lose too much
in the determinant. Instead we eliminate its columns while keeping
the ratios of consecutive entries close to linear functions.
Write $c_0=2^{-16}$.

\begin{theorem}\label{schurzero}
For a partition $\xi$ of $n>0$ with maximal hook length
$H=\xi_1+\ell(\xi)-1$, the specialization of $s_\xi$ at
$p_1=1$ is nonzero throughout the closed complex polydisk
\[
                  |p_j|\le(c_0/H)^{j-1}\qquad(2\le j\le H).
\]
There is no restriction on $p_j$ for $j>H$.
\end{theorem}

\begin{proof}
Write $h_k$ for the specialized complete symmetric functions, with
$h_0=1$ and $h_k=0$ for $k<0$. They satisfy
\[
              k h_k=\sum_{j=1}^k p_j h_{k-j}
\]
by differentiating their generating function. Only $h_k$ with $k\le H$
occur in Jacobi--Trudi.

\smallskip\noindent\emph{Interpolating the ratios.}
For $f(X)=\sum f_i X^i$ and $r>0$ set
$\|f\|_r=\sum |f_i|r^i$. This norm is submultiplicative and
$\|f(X-a)\|_r\le\|f\|_{r+|a|}$. Put $h=1/H$ and define successively
\[
 b_0(X)=X,\qquad
 b_t(X)=\frac{X}{
       1+\displaystyle\sum_{j=2}^{t+1}p_j H^{j-1}
             \prod_{l=1}^{j-1} b_{t-l}(X-lh)}
       \quad(1\le t\le H).
\]
In the last formula set $p_{H+1}=0$ for this auxiliary construction,
regardless of its given value. Put $r_t=67-th$. Inductively
$\|b_t\|_{r_t}\le128$ and
\begin{equation}\label{zeroinitial}
                   \|b_t-X\|_{r_t}\le 67/510<1/4.
\end{equation}
Indeed $r_t+lh=r_{t-l}$. The norm of the correction to one in the
denominator is bounded by
$\sum_{l\ge1}(128c_0)^l=1/511$. Expanding its reciprocal by the
geometric series proves both estimates. These denominators are
nonzero throughout their respective closed disks.

For every $0\le k\le t\le H$ we have $h_k\ne0$ and
\[
                b_t(kh)=\frac{h_{k-1}}{H h_k}.
\]
To check this, first note $b_t(0)=0$. Induct on $t$.
For $k>0$ the terms $j>k$ in the denominator include the factor
$b_{t-k}(0)$ and vanish. For $2\le j\le k$ the product telescopes
to $h_{k-j}/(H^{j-1}h_{k-1})$. The denominator thus equals
$k h_k/h_{k-1}$, which proves nonvanishing and the formula.
This construction only requires a triangular set of exact ratios.

\smallskip\noindent\emph{Eliminating a row.}
Let $l=\ell(\xi)$ and $k_i=\xi_i+l-i$ for $1\le i\le l$.
The numbers $x_i=k_i h$ are distinct in $[0,1]$.
Reverse the Jacobi--Trudi columns and index them by $j=0,\ldots,l-1$.
The entries are $h_{k_i-j}$. Divide row $i$ by $h_{k_i}$ and
column $j$ by $H^j$. The resulting columns are evaluations at $x_i$
of the functions
\[
 P_j(x)=\prod_{m=0}^{j-1}a(x,mh),\qquad
                  a(x,y)=b_H(x-y),\qquad P_0=1 .
\]
For $j\le k_i$ this follows by telescoping. For $j>k_i$ the product
contains $b_H(0)$ and is zero, just as the complete symmetric function
with negative index is zero. All arguments, even those below zero,
are in the disk of \eqref{zeroinitial}.

Suppose a matrix of this form uses the function $a$, and the row
at $x=u$ is to be eliminated. For a series $f$ put
\[
                 D_u f(x)=\frac{f(x)-f(u)}{x-u},
\]
with the removable singularity filled in. Applied to $a(x,y)$
this operator acts only on $x$. In order of decreasing $j$, replace
column $j+1$ by column $j+1$ minus $a(u,jh)$ times column $j$.
Then expand along the row at $u$, whose entries have become
$1,0,\ldots,0$. The remaining columns are evaluations of
\[
       P_j(x)(x-u)D_u a(x,jh).
\]
Provided $D_u a(x,mh)\ne0$ at the relevant points, remove the
nonzero row factors $(x-u)D_u a(x,0)$. The new columns are successive
products of the same form with
\begin{equation}\label{zerostep}
             a^+(x,y)=a(x,y)\frac{D_u a(x,y+h)}{D_u a(x,y)}.
\end{equation}
Indeed these new factors telescope. It remains to control the
divided differences for at most $l-1\le H$ steps.

\smallskip\noindent\emph{Controlling the divided differences.}
Use the norm $\|\cdot\|_2$ in the $x$ variable. For $|u|\le1$,
$\|D_u f\|_2\le\|f\|_2$ since
$D_u x^i=\sum_{j=0}^{i-1}x^{i-1-j}u^j$ has norm at most $2^i-1$.
At any step write
\[
 a=x-y+E(x,y),\qquad E=\sum_{j\ge0} E_j(x)y^j,\qquad
 f(r)=\sum_{j\ge0}\|E_j\|_2\, r^j .
\]
Thus $f$ is nondecreasing and convex on its interval of convergence.
The corresponding norm of $E(x,y+h)-E(x,y)$ at radius $r$ is
at most $f(r+h)-f(r)$ by the binomial theorem. Since
$D_u(x-y)=1$, equation~\eqref{zerostep} gives
\[
 E^+=E+\frac{x-y+E}{1+D_u E}\,
                   D_u\big(E(x,y+h)-E(x,y)\big).
\]
Hence, provided $f(r)<1$ and $f(r+h)<\infty$, the new norm satisfies
\begin{equation}\label{zeroiteration}
 f^+(r)\le f(r)+\frac{2+r+f(r)}{1-f(r)}\big(f(r+h)-f(r)\big).
\end{equation}

After $t$ eliminations use the radius $R_t=67\E^{-2th}-3$.
We claim that the current $f(R_t)\le1/4$. Initially $R_0=64$,
so the claim follows from $\|b_H-X\|_{66}\le1/4$ by expanding
$b_H(x-y)-(x-y)$. For the induction step put $r=R_{t+1}$ and
$M=2(r+3)$. Then $R_t-r=(r+3)(\E^{2h}-1)\ge Mh$ and
$(2+r+f(r))/(1-f(r))\le M$. Convexity gives
\[
 f^+(r)\le f(r)+M(f(r+h)-f(r))\le f(r+Mh)\le f(R_t)\le1/4 .
\]
This proves the claim, including convergence at the new radius.
Since $R_H>5$, at every step $|D_u a(x,y)-1|\le1/4$
for $|x|\le2$, $|y|\le1$. Every row factor removed above is
nonzero. The last matrix has the single entry $1$.
\end{proof}

\section{Positivity from the three largest hooks}\label{geomsec}

Consider the contribution of the identity to \eqref{charsum}.
Even a single other class can give a larger contribution in the
range of Theorem~\ref{geom}. For example, take three equal rectangles
$\xi=(a^b)$ with $a=u^2$, $b=2^{65}u$ and $n=ab$. As $u\to\infty$,
$H(\xi)^3/n^2\to2^{-130}$. The normalized character of a transposition
is $(a-b)/(n-1)$. Indeed, by \eqref{frob} the ratio of the coefficients
of $x^{n-1}$ and $x^n$ in $s_\xi(1^x)$ is $\binom n2\chi^\xi(2,1^{n-2})/f^\xi$. By the
hook-content formula \eqref{hookcontent} it is also
$\sum_{(i,j)\in\xi}(j-i)=n(a-b)/2$. Thus the ratio of the contribution
of the transpositions to that of the identity is
\[
             \binom n2\left(\frac{a-b}{n-1}\right)^3
                       \longrightarrow\infty .
\]
We group the terms by their nontrivial cycles, pass to logarithms,
and estimate the normalized sum after a translation.

For this section assume the hook bound of Theorem~\ref{geom}. Write $(\xi_1,\xi_2,\xi_3)=(\lambda,\mu,\nu)$,
$f_i=\chi^{\xi_i}(1^n)$, $r_i=\chi^{\xi_i}/f_i$ and
$b_i=2^{17}H(\xi_i)$. Set
\[
 \theta=b_1b_2b_3/n^2,\qquad \tau_j=n\theta^{j-1}/j
                       \qquad(2\le j\le n).
\]
Thus $\theta\le2^{-77}$. The factor $\tau_j$ will record a cycle
of length $j$ in the character formula.

\subsection{Normalization}
Indices $j$ run from $2$ through $n$. For a multi-index
$\alpha=(\alpha_j)$ let $D=\sum_j j\alpha_j$, $k=\sum_j\alpha_j$,
$\alpha!=\prod_j\alpha_j!$ and
$\alpha^+=1^{n-D}\prod_j j^{\alpha_j}$ in cycle notation if $D\le n$.
Give $x_j$ weight $j$. With $(n)_D=n!/(n-D)!$ put
\begin{align*}
 R_i(D,k)&=\frac{(n)_D}{n^k b_i^{D-k}}
       \left(\frac{n^D}{(n)_D}\right)^{\epsilon_i},
            & (\epsilon_1,\epsilon_2,\epsilon_3)&=(1,1,0),\\
 F_i(x)&=\sum_{D\le n}R_i(D,k)r_i(\alpha^+)\frac{x^\alpha}{\alpha!},
            & K_i(x)&=[\mathrm{weight}\le n]\log F_i(x).
\end{align*}
The sum runs over multi-indices, and the logarithm is formal at
zero since $F_i(0)=1$. Write $\mathcal T_n V=\sum_{q=0}^n[w^q]V(w)$.
Take three lists of variables $x_i=(x_{ij})_{j=2}^n$, $i=1,2,3$,
and write $\partial_{ij}=\partial/\partial x_{ij}$. For the identity
contribution $P=f_1f_2f_3/n!$, \eqref{charsum} gives
\begin{equation}\label{geomop}
 \frac{g(\lambda,\mu,\nu)}{P}
 =\mathcal T_n\left.
   \exp\!\left(\sum_j w^j\tau_j\partial_{1j}\partial_{2j}\partial_{3j}\right)
                \prod_{i=1}^3 F_i(x_i)\right|_{x=0}.
\end{equation}
Indeed $\prod_i R_i(D,k)\prod_j\tau_j^{\alpha_j}
=(n)_D/\prod_j j^{\alpha_j}$. Division by $\alpha!$ from the
exponential gives the size of the conjugacy class of $\alpha^+$.

\subsection{A bound on the logarithmic derivatives}
The normalization above puts the factor $(n)_D$ in just one of the
three series. We first estimate the logarithm of that series using
Theorem~\ref{schurzero}, then account for the change of normalization
in each of the other two.

\begin{lemma}\label{geomlog}
For $1\le D\le n$ and $A=2^5$,
\[
            |\partial^\alpha K_i(0)|\le k! A^D n^{1-k}.
\]
\end{lemma}
\begin{proof}
First set $\epsilon_i=0$. By \eqref{frob}, $F_i$ then equals
$n!s_{\xi_i}/f_i$ at $p_1=1$, $p_j=jx_j/(n b_i^{j-1})$.
Since $j\le 2^{j-1}$, Theorem~\ref{schurzero} gives nonvanishing
for $|x_j|\le n$. For $|y_j|\le1$ the polynomial $F_i(nzy)$
in $z$ has degree at most $n$, constant term one and all its zeros
outside the closed unit disk. Factoring into linear factors bounds
$|[z^k]\log F_i(nzy)|$ by $n/k$. Cauchy's inequality in $y$
bounds the coefficient of $y^\alpha$ by $n/k$. Since this
coefficient equals $n^k\partial^\alpha K_i(0)/\alpha!$ for
$D\le n$, we obtain the bound $(k-1)!n^{1-k}$.

To restore $\epsilon_i=1$, view $\partial^\alpha F_i(0)$ as a
moment on $k$ ordered positions, each of length $j$ carrying $j$
consecutive letters. By \eqref{moment} this moment is a sum over
set partitions of the positions, weighted by products of logarithmic
derivatives on their blocks. The change of normalization multiplies
the moment by
\[
        \frac{n^D}{(n)_D}=\prod_{v=1}^D(1-(v-1)/n)^{-1}.
\]
The geometric series expands this factor into lists of pairs
$(u,v)$ of letters, $u<v$, weakly ordered by $v$, weighted by
$1/n$ per pair. Join positions in each block, and also the
positions containing the endpoints of every pair. The corrected
logarithmic derivative is the sum over connected structures.
Indeed restriction to a component preserves the order of its
letters and gives the same expansion after relabeling, keeping $n$ fixed. The lists
merge uniquely in order of $v$, as ties occur within a single
component. Thus the moments satisfy the set-partition formula
with these connected sums, which by uniqueness in \eqref{moment}
are the corrected logarithmic derivatives. All list sums converge
absolutely since $D\le n$.

With $k-a$ blocks at least $k-1-a$ pairs are necessary. Lists with
at least $b$ pairs have total weight at most
$(D/n)^b D^D/D!\le (D/n)^b\exp(D)$, by replacing $1/n$ with
$1/D$. The sum of products of block factorials over set partitions
with $k-a$ blocks equals
$k!\binom{k-1}a/(k-a)!\le 2^k k^a$, by ordering the positions
and inserting cuts. Hence the derivative is bounded by
\[
 2^k\exp(D)\sum_{a=0}^{k-1}(k/n)^a(D/n)^{k-1-a}
 \le 2^k\exp(D)k(D/n)^{k-1}\le k! A^D n^{1-k},
\]
using $D^{k-1}\le\exp(D)(k-1)!$.
\end{proof}

\begin{remark}
Let $\sigma_1,\ldots,\sigma_k$ be disjoint cycles with $\alpha_j$
cycles of length $j$. For the normalized character $r_i$, define
their joint cumulant $\kappa_i$ by the set partition formula
\eqref{moment}, taking the moment on $B\subseteq\{1,\ldots,k\}$
to be $r_i(\prod_{a\in B}\sigma_a)$. When $\epsilon_i=1$, the
normalization of each moment gives
\[
       \partial^\alpha K_i(0)=(n/b_i)^{D-k}\kappa_i
            \qquad(D\le n).
\]
For balanced diagrams and fixed cycles, Lemma~\ref{geomlog} thus
gives $\kappa_i=O(n^{-(D+k-2)/2})$. This is the order in the
character factorization property of \'Sniady
\cite[Thm.\ and Def.~3.1, Eq.~(3.1) and Example~3.6]{Sniady}.
For estimates on individual character values see also \cite{FS}.
Here we need the dependence on the shape, the number of cycles
and their lengths, since the sum in \eqref{geomop} includes all
cycle types up to weight $n$.
\end{remark}

\subsection{Centering the character sum}
\begin{proof}[Proof of Theorem~\ref{geom}]
We choose the translation so that the one-element blocks in
\eqref{moment} disappear at $w=1$. This gives the extra powers of
$n^{-1/2}$ needed to control the error. 
Take $M=2A$ and $q=\theta M^6\le2^{-41}$. For real $m_{ij}$
with $|m_{ij}|\le M^j$ put
\[
 z_{ij}(w)=w^j\tau_j\prod_{r\ne i}m_{rj},\qquad
 c_j=-2\tau_j\prod_i m_{ij},\qquad \Delta_{ij}=\partial_{ij}-m_{ij}.
\]
Since $3j\le6(j-1)$,
\begin{equation}\label{geomsmall}
     \frac1n\sum_j 4^j\tau_j M^{3j}\le
              \sum_{j\ge2}4^j q^{j-1}/j<2^{-37}.
\end{equation}
For $|w|\le4$, let $u=\sum_j A^j|z_{ij}(w)|/n<2^{-37}$.
Taylor expansion and Lemma~\ref{geomlog} give
\begin{align*}
 |K_i(z_i(w))|&\le nu/(1-u),\\
 |\partial^\alpha K_i(z_i(w))|
   &\le k!n^{1-k} A^D(1-u)^{-k-1}
       \le k! n^{1-k} M^D \qquad(k\ge1).
\end{align*}
Here the additional derivatives of order $r$ contribute the factor
$\binom{k+r}{r}u^r$ by the multinomial theorem, and $D\ge2k\ge k+1$ for $k\ge1$.
The continuous map $m\mapsto ((\partial_jK_i)(z_i(1)))_{i,j}$
therefore preserves the real box $|m_{ij}|\le M^j$.
In fact the map is a contraction in
$\|m\|_*=\max_{i,j}|m_{ij}|/M^j$. A change from $m$ to $m'$ changes
$z_{i\ell}(1)$ by at most
$2\tau_\ell M^{2\ell}\|m-m'\|_*$. On the segment joining the
two arguments the same bound on $u$ holds, so the mixed second
derivative of $K_i$ is at most $2M^{j+\ell}/n$ in modulus. The
Lipschitz constant is therefore at most
$4\sum_{\ell=2}^n\tau_\ell M^{3\ell}/n<1/2$ by \eqref{geomsmall}.
Starting at zero, successive differences of iterates decay
geometrically. The iterates thus converge to a real fixed point $m$.

\smallskip\noindent\emph{Translation.}
Let $\mathcal B$ consist of the four subsets $B\subseteq\{1,2,3\}$
of size at least two and put $a_{jB}=\tau_j\prod_{i\notin B}m_{ij}$.
The identity
\[
 \tau_j\prod_i\partial_{ij}
  = c_j+\sum_i z_{ij}(1)\partial_{ij}
       +\sum_{B\in\mathcal B}a_{jB}\prod_{i\in B}\Delta_{ij}
\]
follows by expansion. All operators commute. After multiplication by
$w^j$ and exponentiation, the linear terms translate evaluation to
$z_i(w)$. Write $\Delta_i^\alpha=\prod_j\Delta_{ij}^{\alpha_j}$
and set
\[
 Z(w)=\exp\!\left(\sum_j c_j w^j+\sum_i K_i(z_i(w))\right),\qquad
 G_{i,\alpha}(w)=
  \left.e^{-K_i(x_i)}\Delta_i^\alpha e^{K_i(x_i)}\right|_{x_i=z_i(w)} .
\]
For $E=(E_{jB})$ a nonnegative integer array write
$d=\sum_{j,B} j E_{jB}$, $k=\sum_{j,B} E_{jB}$ and
$E_{ij}=\sum_{B\ni i}E_{jB}$, $E_i=(E_{ij})_{j=2}^n$, with $D_i=\sum_j jE_{ij}$,
$k_i=\sum_j E_{ij}$. Equation~\eqref{geomop} becomes
\begin{equation}\label{geomexpand}
 \frac{g(\lambda,\mu,\nu)}{P}=\mathcal T_n V,\qquad
 V(w)=Z(w)\sum_{E:\,d\le n} w^d
   \left(\prod_{j,B}\frac{a_{jB}^{E_{jB}}}{E_{jB}!}\right)
   \prod_i G_{i,E_i}(w).
\end{equation}
To see why we may replace $F_i$ by $\exp K_i$, consider a monomial
of weight $s$ in their difference. We have $s>n$. Applying
$\Delta_i^{E_i}$ lowers the weight by at most $D_i$. Since
$z_{ij}(w)$ is a multiple of $w^j$, substitution gives order
at least $s-D_i$ in $w$. The factor $w^d$ raises this to at least
$s$, as $d\ge D_i$. Thus the monomial contributes nothing to
$\mathcal T_n V$. The sum defining $V$ is finite and $V$ is entire.
By \eqref{geomsmall}
the exponent of $Z$ has modulus at most $2^{-33}n$ on $|w|\le4$.
In particular $Z(1)\ge\exp(-2^{-33}n)$.

\smallskip\noindent\emph{Bounds after translation.}
For $p=k_i$ we claim
\begin{align*}
 \max_{|w|\le4}|G_{i,E_i}(w)|&\le16^p M^{D_i},\\
 |G_{i,E_i}(1)|&\le16^p M^{D_i}\sqrt{p!}\,n^{-p/2}.
\end{align*}
Expand $\exp(K_i(x+t)-K_i(x)-\sum_j m_{ij}t_j)$.
The derivative is a set-partition sum on $p$ positions.
After extracting $M^{D_i}$, each block of size $r\ge2$
contributes at most $r! n^{1-r}$ in modulus and each singleton
at most two. At $w=1$ the singletons vanish by the fixed point
condition. Thus for $p>0$ the two sums after extraction are bounded by
\[
  2^p p![t^p]\exp\left(\frac{t}{1-t/n}\right),
  \qquad p![t^p]\exp\left(\frac{t^2/n}{1-t/n}\right),
\]
respectively. Evaluate the nonnegative series at $p/2$ and
$\sqrt{pn}/2$, respectively. Both exponents are at most $p$
because $p\le n$. Use $p!\le p^p$ and $p!p^{-p/2}\le\sqrt{p!}$.
For $p=0$ the claim is immediate.

\smallskip\noindent\emph{Summing the error.}
Since $k_i\le k$ and $\sum_i k_i\ge2k$, for $k>0$ we have
\[
 n^{k-\sum_i k_i/2}\prod_i\sqrt{k_i!}\le k!
\]
by $k_i!\le(k!)^{k_i/k}$ and $k!\le n^k$. The powers of $M$
from the $G$'s and the $a_{jB}$ together contribute at most
$M^{3d}$. Consequently summing first at fixed $k$ by the multinomial
theorem gives
\[
 \left|V(1)/Z(1)-1\right|
 \le\sum_{k\ge1}\left(4\cdot16^3
        \sum_{j\ge2} q^{j-1}/j\right)^k < 2^{-20}.
\]
On $|w|=4$ use the first bound on $G$ instead. Extending the
nonnegative majorant to all arrays in~\eqref{geomexpand} gives
\[
 \max_{|w|=4}|V(w)|
 \le\exp\left(2^{-33}n+4\cdot16^3\sum_j4^j\tau_j M^{3j}\right)
 \le\exp(2^{-20}n).
\]
Cauchy's coefficient estimate now gives
$|\mathcal T_n V-V(1)|\le4^{-n}\exp(2^{-20}n)/3< Z(1)/4$.
Thus $g(\lambda,\mu,\nu)\ge P Z(1)/2>0$.
\end{proof}

\section{Targets with a long first row}\label{sec:longrow}

Manivel \cite[Theorem~1 and Corollary~1]{Manivel} computes stable
rectangular Kronecker coefficients in terms of invariants.
We will need a version of this calculation for a source with
unequal parts. In this case we obtain a lower bound in terms of
the dimension of the representation indexed by the tail. It is
important here to include the case when the size of the tail
equals the number of rows.

With the notation of Section~\ref{laurent}, let $U$ have $r$
letters and set $W=UU^{-1}$. The difference $W-1$ is the formal
alphabet for which $p_i[W-1]=p_i[U]p_i[U^{-1}]-1$.

\begin{lemma}\label{lem:tailidentity}
Let $\alpha\vdash m$ have $r\ge1$ rows, and let $\nu\vdash k$ with
$k\le\alpha_r$ and $2k\le m$. Then
\begin{equation}\label{eq:longcoeff}
 s_\alpha[U]s_\nu[W-1]=
 \sum_{\substack{\beta\vdash m\\\ell(\beta)\le r}}
       g(\alpha,\beta,\nu[m])s_\beta[U].
\end{equation}
In particular,
\[
 g(\alpha,\alpha,\nu[m])=
   [1]_U\,s_\alpha[U^{-1}]s_\alpha[U]s_\nu[W-1].
\]
If $\alpha$ is nonrectangular and $k\le r$, then
$g(\alpha,\alpha,\nu[m])\ge f^\nu$.
\end{lemma}
\begin{proof}
Through degree $k$ in a second alphabet $V$ we have
\[
 s_\alpha[U+V]\equiv s_\alpha[U]\,\mathcal H[U^{-1}V].
\]
Indeed by Cauchy the coefficient of $s_\gamma[V]$ on the right is
$s_\alpha[U]s_\gamma[U^{-1}]$. If $\ell(\gamma)>r$ both
coefficients vanish. Otherwise this product is polynomial since
$\gamma_1\le k\le\alpha_r$. Indeed, $s_\alpha[U]$ is divisible by
$(u_1\cdots u_r)^{\alpha_r}$, and multiplication by
$(u_1\cdots u_r)^{\gamma_1}$ clears the negative powers of
$s_\gamma[U^{-1}]$. Its coefficient at $s_\theta[U]$ is therefore
\[
 [1]_U s_\alpha[U]s_\gamma[U^{-1}]s_\theta[U^{-1}]
       = c^\alpha_{\theta,\gamma}
\]
by \eqref{laurentscalar} and \eqref{LR}, as on the left.

For the next step we use the generating series of Briand, McNamara,
Orellana and Rosas \cite[Lemma~2.2, Eq.~(2.12)]{BMOR}. In our
notation, for $2k\le m$ it gives
\[
 (s_{\nu[m]}*s_\alpha)[U]
     =[s_\nu[X]]\,\frac{s_\alpha[U(1+X)]}{\cH[X]} .
\]
Indeed, by \eqref{kronschur} we have
\[
 s_\alpha[U(1+X)]=
    \sum_{\beta,\rho\vdash m}g(\alpha,\beta,\rho)
                   s_\beta[U]s_\rho[1+X].
\]
Through degree $k$ only $\rho=\tau[m]$, $|\tau|\le k$, can enter.
Since $m-|\tau|\ge k$, interlacing with $\tau[m]$ in these degrees
is equivalent to adding a horizontal strip to $\tau$. Thus
$s_{\tau[m]}[1+X]\equiv s_\tau[X]\cH[X]$ by Pieri, proving the formula.

Substituting $V=UX$ in the first identity of the proof now gives
\[
 (s_{\nu[m]}*s_\alpha)[U]
     =s_\alpha[U]\,[s_\nu[X]]\,\cH[(W-1)X]
     =s_\alpha[U]s_\nu[W-1],
\]
by \eqref{cauchy}. This proves \eqref{eq:longcoeff}. In particular,
$s_\nu[W-1]$ is Schur Laurent positive, by taking $\alpha=(A^r)$
for $A$ sufficiently large.

Suppose now that $\alpha$ is nonrectangular. Then $r\ge2$ and
\[
 s_\alpha[U]s_\alpha[U^{-1}]\ \succeq\ p_1[W]
          =1+s_{(1,0^{r-2},-1)}[U]
\]
in the Schur Laurent order. The coefficient at $s_{(0^r)}$ on the left is
one. Its pairing with $p_1[W]$ is
$[1]_U(s_\alpha p_1)[U](s_\alpha p_1)[U^{-1}]$,
the number of addable corners in the first $r$ rows, at least two.
Here the decomposition of $p_1[W]$ follows by multiplying
$p_1[U]e_{r-1}[U]$ by $(u_1\cdots u_r)^{-1}$ and applying Pieri.
By \eqref{eq:longcoeff} our coefficient is therefore at least
$[1]_U p_1[W]s_\nu[W-1]$.

To compute this bound put
\[
 B_r[X]=[1]_U\mathcal H[WX]
     =\sum_{\ell(\theta)\le r}(s_\theta*s_\theta)[X],\qquad
 B[X]=\prod_{i\ge1}\frac1{1-p_i[X]},\qquad
 D[X]=\frac{B[X]}{\mathcal H[X]} .
\]
The first identity follows by applying Cauchy to $U^{-1}$ and
$UX$ and then taking the indicated coefficient. Without the length
bound the sum is $B[X]$, since the coefficient of $p_\kappa$ in the full
sum is $\sum_{\theta\vdash|\kappa|}\chi^\theta(\kappa)^2/z_\kappa=1$
by character orthogonality. Consequently $D[X]$ is Schur positive.
Indeed in degrees at most $r$ it equals
$[1]_U\mathcal H[(W-1)X]$, whose coefficients are nonnegative
by the rectangular specialization of \eqref{eq:longcoeff},
and $r$ may be arbitrarily large. Moreover its degree $r$ part
dominates $h_r$ for $r\ge2$, since
$D[x]=\prod_{i\ge2}(1-x^i)^{-1}$ in one letter.

Through degree $r+1$ we have $B_r\equiv B-h_{r+1}$, the only omission
being $s_{(1^{r+1})}*s_{(1^{r+1})}=h_{r+1}$. Hence through degree $r$,
\[
 [1]_U p_1[W]\mathcal H[(W-1)X]
   =\frac{\partial B_r[X]/\partial p_1[X]}{\mathcal H[X]}
   \equiv \frac{D[X]}{1-p_1[X]}-h_r[X].
\]
The constant term $D[0]=1$ supplies $p_1^k$ in degree $k$.
At $k=r$ the degree $r$ part of $D$ absorbs the subtracted
$h_r$. By Cauchy the $s_\nu[X]$ coefficient on the left is
$[1]_U p_1[W]s_\nu[W-1]$, which is therefore at least $f^\nu$.
\end{proof}

\begin{lemma}\label{lem:longrow}
Suppose $\lambda=\lambda'\vdash n$ has Durfee size $d$ and
$\nu\vdash k$ with $k\le d$ and $2k\le n$.
If $\lambda$ is not a square, then $g(\lambda,\lambda,\nu[n])\ge f^\nu$.
For $\lambda=(d^d)$ the coefficient vanishes exactly when
$\nu\in\{(1),(1^2),(1^4),(1^6),(2,1),(3,1)\}$.
Both assertions also hold with the target conjugated.
\end{lemma}
\begin{proof}
Suppose the top $d$ rows form a nonrectangle $\alpha$.
They all have length at least $d$, and
$|\alpha|\ge d^2\ge2k$ since $d\ge2$. Apply
Lemma~\ref{lem:tailidentity} and adjoin the remaining rows
$\beta$ to each source, adding $(|\beta|)$ to the target.
The lower bound persists by semigroup monotonicity applied to
the two conjugated sources, since $g(\beta',\beta',(|\beta|))=1$.
If the top $d$ rows have common length $L>d$, self-conjugacy
forces $\lambda=(L^d,d^{L-d})$. Apply Lemma~\ref{lem:tailidentity}
directly with $r=L$ and $\alpha_r=d$. This includes $d=1$
for a nonsquare. If $L=d$ the diagram is a square.

For a square the answer is $[s_\nu]D$ by
\eqref{eq:longcoeff} and $k\le d$. This is the stable rectangular
coefficient of Manivel \cite[Corollary~1]{Manivel}.
Its exact zero set is given by Ikenmeyer and Panova
\cite[Remark~2.2 and Corollary~5.1]{IP}.
The empty tail gives one. Conjugating one source together
with the target proves the last assertion.
\end{proof}

\section{Rectangular targets and bounded changes}\label{fixed}
We first prove a criterion for the positivity of $g(\lambda,\lambda,\mu)$.
The columns of $\mu$ specify the sizes of the determinants in a
polynomial. Equal-height columns of $\lambda$ specify sets of variables
in which the polynomial must be symmetric. We use the criterion twice,
first to keep track of the bounded changes to two rectangles, and then
to handle arbitrary distributions of column heights after dilation.

\subsection{Symmetrizing columns of a diagram}\label{alt:subsection}

We use brackets as in \eqref{bracket}. The following lemma
compares the two symmetrizations of a product of brackets obtained
by grouping first the rows and then the columns of a diagram.
The use of polytabloids is motivated by the cyclic construction
in \cite{Saxl}, see also \cite[Lemma~1.2]{Slonim}. For a rectangle,
the connection between products of linear forms and symmetric
Kronecker coefficients also arises in the study of the Chow
variety and the determinant orbit closure, see \cite{BIH}.
Here we allow several groups of columns of different heights
and keep track of the cells outside these groups.

\begin{lemma}[A column test]\label{alt:resource}
Let $\lambda,\mu\vdash n$, and $N\ge\ell(\mu)$. Divide some
columns of $\lambda$ into groups, with $h_g$ columns of height
$R_g$ in group $g$. Assume $h_g\ge R_g(R_g-1)$ for each group. Write
$\delta_i$ for the number of remaining cells in row $i$ and
$d=\sum_i\delta_i$.

Suppose $P$ is a linear combination of bracket products of shape
$\mu$ in the following variables, every product having the
indicated degrees.
\begin{itemize}
\item $z_{g,1},\ldots,z_{g,R_g}$ each of degree $h_g$, for every $g$,
\item one further vector $y$ of degree $d$.
\end{itemize}
Assume $P$ is symmetric in each group of vector variables.
Substitute $z_{g,i}=z_i$ and polarize the $d$ occurrences of $y$
onto the list of $\delta_i$ copies of $z_i$, for all $i$ together.
The polarization averages over all $d!$ assignments of this list
to the occurrences, and is omitted if $d=0$.
If the resulting polynomial is nonzero then
$g(\lambda,\lambda,\mu)>0$.
\end{lemma}
\begin{proof}
Number the cells of $\lambda$ and let $A,C$ be the normalized
averages of its row and column groups in $\mathbb C[\sym_n]$.
For each cell introduce a slot for one vector of length $N$.
Equip the space of multilinear polynomials in these slots with the
inner product making the coordinate monomials orthonormal. Permuting
slots is unitary, so $A,C$ are self-adjoint projections.

\smallskip\noindent\emph{The target.}
Polarize every vector variable of $P$ into its own set of slots,
using row $i$ of group $g$ for $z_{g,i}$ and all remaining slots
for $y$. Call the resulting multilinear polynomial $p$. By the
polytabloid realization of Section~\ref{poly}, $p$ and all its
translates lie in a single copy of $[\mu]$. When every slot in row $i$ is
specialized to $z_i$, both $p$ and $Ap$ give exactly the polynomial
in the hypothesis. In particular $Ap\ne0$.

\smallskip\noindent\emph{The columns of the source.}
Let $A_0$ average within each row of each group separately, fixing
the remaining slots. We have $AA_0=A$. By Lemma~\ref{alt:foulkes}
we can expand $P$ into a sum of products of \eqref{foulkesproduct}
over the groups, times homogeneous polynomials in $y$. The expansions
can be made simultaneously by taking bases in the disjoint sets of
variables. For each summand put the same form $L_a$ on every slot
of column $a$ in its group. Fully polarize its polynomial in $y$
over the remaining slots. These slots are a union of entire
columns. Summing gives a multilinear polynomial $f$ with
$Cf=f$ and $A_0f=p$, by polarization. In particular $Af=AA_0f=Ap$. Thus
\[
              0<\|Ap\|^2=\langle Ap,f\rangle=\langle CAp,f\rangle .
\]

\smallskip\noindent\emph{The tensor square.}
Let $t$ be our numbering of $\lambda$, with polytabloid $e_t$.
Map a pair of row tabloids to zero if they are
different, and send
\[
               \{gt\}\otimes\{gt\}\longmapsto gAp .
\]
This is a well-defined equivariant linear map into our copy of
$[\mu]$, since $Ap$ is fixed by the row group. The tabloids
$\{ct\}$ are distinct as the row and column groups intersect
trivially. Thus only equal terms in the two column sums contribute, and
\[
        e_t\otimes e_t\longmapsto
          \sum_{c\in C_t}\sgn(c)^2\,cAp=|C_t|CAp\ne0.
\]
Restriction to $[\lambda]^{\otimes 2}$ proves the lemma. In fact
the map is symmetric in the two tabloids, so the constituent
occurs in $\Sym^2[\lambda]$.
\end{proof}

\subsection{Separating the permutations}

In the column test, symmetrization can produce cancellations.
We construct a factor that makes just one summand survive at a
chosen evaluation. The construction uses four consecutive indices
at a time, read cyclically.

\begin{lemma}\label{alt:separate}
Let $j\ge2$, $R\ge\max\{5,j+2\}$, and $N\ge j$. Put
\[
             b=2j\big(R(R-1)(R-2)(R-3)-24\big).
\]
There exist real vectors $v_1,\ldots,v_R$ of length $N$ and a
linear combination $F$ of products of size-$j$ brackets, each
product of degree $b$ in each of $z_1,\ldots,z_R$, such that
\[
       F(v_1,\ldots,v_R)\ne0,\qquad
       F(v_{\sigma(1)},\ldots,v_{\sigma(R)})=0
                     \quad(1\ne\sigma\in\sym_R).
\]
Every bracket on distinct $v_i$ of size at most $N$ is nonzero.
\end{lemma}
\begin{proof}
Take $v_i=(1,t_i,\ldots,t_i^{N-1})$ for distinct real $t_i$,
so the last assertion follows from the Vandermonde determinant.
For an ordered quadruple $Q=(a,c,e,f)$ of distinct indices write
\[
        r(Q)=\frac{(t_c-t_a)(t_f-t_e)}
                         {(t_e-t_a)(t_f-t_c)} .
\]
Choose the $t_i$ so that quadruples with different underlying sets
have different values. This is possible since $r(Q)$ depends
nontrivially on each of its four arguments. After clearing denominators
there are just finitely many nonzero polynomials to avoid.

For every cyclic interval $Q=(a,c,e,f)$ of four consecutive indices
in $1,\ldots,R$, let $I$ be the next $j-2$ indices, disjoint from
$Q$ since $j+2\le R$. Abbreviate the bracket on the variables
indexed by $I,a,c$ to $[I,a,c]$. Set
\[
 U_Q=[I,a,c][I,e,f],\qquad V_Q=[I,a,e][I,c,f].
\]
They have the same multidegree. At any permutation $v_\sigma$
of the list, the Vandermonde factors involving $I$ cancel, giving
$U_Q(v_\sigma)/V_Q(v_\sigma)=r(\sigma Q)$.
Take
\[
 F=\prod_{Q\ {\rm cyclic}}\ \
       \prod_{\substack{Q'\ {\rm ordered}\\
                       \operatorname{set}(Q')\ne\operatorname{set}(Q)}}
                    (U_Q-r(Q')V_Q),
\]
where the second product runs over all ordered quadruples of distinct
indices with the indicated restriction. It has $R(R-1)(R-2)(R-3)-24$
factors for each $Q$. Each factor has total degree $2j$ and
the multidegrees for successive intervals are cyclic shifts.
This gives degree $b$ in each variable.

No factor vanishes at $v$. If $\sigma$ changes the underlying set of
some $Q$, the factor indexed by $Q'=\sigma Q$ vanishes at $v_\sigma$.
If all the sets are preserved, so is the difference of each interval
with the next, namely the singleton containing its first index since $R\ge5$.
Thus $\sigma$ is the identity.
\end{proof}

\begin{lemma}[Simultaneous lifting]\label{lift}
Fix integers $j\ge2$ and $R\ge\max\{5,j+2\}$.
Let $\alpha,\beta,\nu,\tau$ be fixed partitions, possibly empty, with
$\ell(\alpha)\le R$, $\ell(\nu)\le j$ and $\ell(\tau)\le R-j$.
There is no restriction on $\ell(\beta)$. For all sufficiently large
integers $w,q$ satisfying
\[
       Rw+|\alpha|+|\beta|=jq+|\nu|+|\tau|
\]
we have
\[
 g\big((w^R+\alpha,\beta),(w^R+\alpha,\beta),
                         (q^j+\nu,\tau)\big)>0.
\]
Here the indicated additions are componentwise within the first
block, and the second block is appended. More explicitly, put
\[
 h=w-\beta_1,\qquad d=R\beta_1+|\alpha|+|\beta|,\qquad
 E=|\nu|+|\tau|-j(\nu_j-\tau_1),
\]
with missing parts taken as zero. For the $b$ of
Lemma~\ref{alt:separate} it suffices to have
\begin{equation}\label{enough}
       h\ge\max\{R(R-1),\,b+E+(j-1)d\}.
\end{equation}
\end{lemma}

\begin{proof}
Write $\lambda=(w^R+\alpha,\beta)$, $\mu=(q^j+\nu,\tau)$.
Set $h=w-\beta_1$, taking the first part of an empty partition
to be zero. There are at least $h$ columns of height $R$ in
$\lambda$. Use $h$ of these as a single group. The remaining
row lengths are $\delta_i=\lambda_i-h$ for $i\le R$ and
$\delta_i=\lambda_i$ otherwise. Their sum $d$ is fixed.
By \eqref{enough} we have $h\ge R(R-1)$, so we may use
Lemma~\ref{alt:resource} with $N=R$. Call $z_1,\ldots,z_R$ the core variables, and write $\mathcal P$ for polarization
of $y$ into the prescribed list with multiplicities $\delta_i$.
The vectors $z_i$ for $i>R$ enter only in this last operation.

Take $v_1,\ldots,v_R$ and $F$ from Lemma~\ref{alt:separate}.
Use the Vandermonde vectors of its proof and set $v_i=v_1$ for
every additional row. Thus the first coordinate of every $v_i$ is one.
The target has
$q+\nu_j-\tau_1$ columns of height $j$ and $E$ cells in all
other columns combined. In fact
\[
        j(q+\nu_j-\tau_1)=Rh+d-E\ge0
\]
by the size equality and \eqref{enough}, so the two blocks of
the target fit. Make a product $G$ of brackets for all
columns of height different from $j$ using distinct core variables within
each bracket, possible since $\ell(\mu)\le R$. Then $G(v)\ne0$.

Reserve $d$ columns of height $j$ for $y$. We can choose a
product $D$ of $d$ brackets, each containing $y$ once and
$j-1$ core variables, for which $\mathcal P D$ is nonzero at
$v$. Indeed the first $j$ coordinates of $v_1,\ldots,v_j$
form a basis of $\mathbb R^j$. Choose linear combinations
$L_2,\ldots,L_j$ of $z_1,\ldots,z_j$ whose first $j$ coordinates
at $v$ are the coordinate vectors $\mathbf e_2,\ldots,\mathbf e_j$,
respectively. Then
\[
 \left.\mathcal P\left([y,L_2,\ldots,L_j]_j^d\right)\right|_v
   =\prod_i [v_i,L_2(v),\ldots,L_j(v)]_j^{\delta_i}=1 .
\]
Expand by multilinearity before polarizing. Some bracket product
$D$ in this expansion has $(\mathcal P D)(v)\ne0$. Take $D=1$
when $d=0$.

We check that there are enough columns of height $j$ for $F$,
$D$ and the remaining factors. Write $b+e_i$ for the degree of
$FGD$ in $z_i$, for $1\le i\le R$. Put $u=h-b$. Since $D$
has degree $d$ in $y$, we have
\[
         \sum_i e_i=E+(j-1)d\le u .
\]
After accounting for $F$ and $D$ the number of available height-$j$
columns is the integer
\[
       l=q+\nu_j-\tau_1-Rb/j-d
               =\frac{Ru-\sum_i e_i}{j}\ge u .
\]
Here $Rb/j$ is the number of brackets in each term of $F$.
Thus the remaining degrees $u-e_i$ are between $0$ and $l$
and sum to $jl$. Realize them by a
product $J$ of $l$ size-$j$ brackets on distinct indices within
each bracket. One can repeatedly subtract one from the $j$
largest remaining degrees. They are positive, and every entry
equal to $l$ must be selected, preserving the bounds with $l-1$
in the next step. We have $J(v)\ne0$.

Finally take $P$ to be the sum of all permutations of $FGDJ$
in the first $R$ variables only, leaving $y$ fixed. Its products
have shape $\mu$ and its degrees are $h$ in each core vector
and $d$ in $y$. Polarize $y$ \emph{after} summing, always using
the original row labels for this polarization. On evaluation at
$v$ every nonidentity term then vanishes by its factor $F$,
while the identity term gives
$F(v)G(v)J(v)(\mathcal P D)(v)\ne0$. Lemma~\ref{alt:resource}
now proves the assertion.
\end{proof}

\subsection{Packing rectangles of fixed height}\label{bp:packing}

To combine columns of different heights we first dilate the
diagram, then use Lemma~\ref{lift} for the remainders.
For a rectangular source with $r$ rows, B\"urgisser, Christandl
and Ikenmeyer \cite[Theorem~1(2)]{BCI} obtain some positive stretch
for each target with at most $r^2$ rows. For the rectangular
targets below we allow a nonrectangular source and obtain every
sufficiently large even stretch.

\begin{lemma}\label{bp:stretch}
Let $j\ge1$, $\gamma\vdash m>0$, $j\mid m$ and $j\gamma_1\le m$.
For every positive even integer $k\ge\ell(\gamma)(\ell(\gamma)-1)$,
\[
               g(k\gamma,k\gamma,((km/j)^j))>0 .
\]
\end{lemma}
\begin{proof}
Put $r=\ell(\gamma)$. Group the columns of $k\gamma$ by height.
If $\gamma$ has $b_s>0$ columns of height $s$, the corresponding
group has $kb_s\ge s(s-1)$ columns. In
Lemma~\ref{alt:resource} take $N=j$ and $d=0$.

Make a list with $kb_s/2$ copies of each label $(s,i)$,
$1\le i\le s$, for every group. Put all labels with the same
row index $i$ consecutively. Their number is $k\gamma_i/2$,
at most $l=km/(2j)$. Assign the list cyclically to $l$ boxes.
Each box receives $j$ labels with distinct row indices, since
the total length of the list is $jl$. For each box take the
\emph{square} of the bracket on the corresponding variables
$z_{s,i}$. Multiply these squares and average over all
permutations of the vector variables within each height group,
independently. This gives a polynomial of the prescribed shape and
degrees.

Specialize $z_{s,i}=z_i=(1,t_i,\ldots,t_i^{j-1})$ for distinct
real $t_i$. Every summand is nonnegative, and all determinants
of the identity summand are nonzero by Vandermonde's formula.
Lemma~\ref{alt:resource} applies.
\end{proof}

\begin{lemma}[A bounded number of rows]\label{bp:bounded}
Fix $j\ge 2$ and $L\ge0$. There is a constant $D=D(j,L)$ with the
following property. Given $B$ and $T$, for all sufficiently large
$n$, if
\[
 \lambda\vdash n,\qquad \ell(\lambda)\le B,\qquad
              D\lambda_1\le n,
\]
then $g(\lambda,\lambda,(a^j)+\tau)>0$ for every partition $\tau$
of length at most $L$ and size at most $T$ for which
$a=(n-|\tau|)/j$ is an integer. This includes the empty partition
$\tau$, giving all pure rectangles of height $j$.
\end{lemma}
\begin{proof}
Let $R_0=\max\{5,j+2,j+L\}$ and take $D=2R_0$.
In $\mathbb R^B$ consider the cone
\[
   x_1\ge\cdots\ge x_B\ge0,\qquad jx_1\le\sum_i x_i .
\]
It is generated by finitely many rational vectors. Indeed, normalize
a nonzero point to have sum one. If there are two distinct values
strictly between $0$ and $1/j$, move the two corresponding blocks
of equal coordinates in opposite directions, preserving the sum.
Moving as far as possible in each direction gives two endpoints
of which the point is a convex combination. At each endpoint two
blocks have merged or a value has reached $0$ or $1/j$. Repeating,
there is at most one distinct interior value, determined by the
sum and the block sizes. There are finitely many such points and
they are rational. Clear denominators, make each size divisible
by $j$ and multiply each generator by a sufficiently large even
integer as in Lemma~\ref{bp:stretch}. Denote the resulting generators by $\gamma_s$.
Every integral point of the cone is of the form
$\delta+\sum_s m_s\gamma_s$ where $m_s$ are nonnegative integers
and $\delta$ ranges over a fixed finite set of partitions. Indeed,
write a nonnegative real combination and round each coefficient down.
The remainder has integral coordinates and belongs to the bounded set
$\{\sum_s c_s\gamma_s:0\le c_s<1\}$.
In particular no divisibility assumption on the original point is
needed.

Choose $M$ so large that Lemma~\ref{lift} applies with $w=M$ to
all these remainders $\delta$, all allowed $\tau$ and all
$R_0\le R\le B$ whenever the sizes are compatible. Here split
$\delta$ after the first $R$ parts and $\tau$ after the first $j$
parts to use the notation of that lemma.
At most $(R_0-1)\lambda_1<n/2$ cells of $\lambda$ lie in columns of
height below $R_0$, so for large $n$ there are at least $M$ columns
of some common height $R\ge R_0$. Remove them and write $\xi$ for
the remainder. It still belongs to the cone. Indeed, for large $n$,
\[
              j\xi_1\le jn/D\le n-MB\le|\xi|
\]
since $j<D$ and $M,B$ are fixed. Apply the decomposition of $\xi$
to obtain
\[
          \lambda=(M^R)+\delta+\sum_s m_s\gamma_s .
\]
Here $RM+|\delta|\equiv n\equiv|\tau|\pmod j$. Hence
$(M^R)+\delta$ has a positive coefficient for target
$(((RM+|\delta|-|\tau|)/j)^j)+\tau$ by Lemma~\ref{lift}.
Each $\gamma_s$ has a positive coefficient for its corresponding
pure rectangle. Adding the triples proves the claim.
\end{proof}

\begin{lemma}[Balanced partitions]\label{bp:packinglemma}
Fix $j\ge2$, $C>0$ and $T\ge0$. For all sufficiently large $n$ and
all $\lambda\vdash n$ with $\max\{\lambda_1,\ell(\lambda)\}\le C\sqrt n$,
\[
                 g(\lambda,\lambda,(a^j)+\tau)>0
\]
for every partition $\tau$ of size at most $T$ with
$a=(n-|\tau|)/j$ integral.
\end{lemma}
\begin{proof}
Enlarge $C$ to at least one, replace $T$ by $\lceil T\rceil$
and use $D=D(j,T)$ from
Lemma~\ref{bp:bounded}. Call a row long if its length is at least
$\sqrt n/(2C)$. At least $n/2$ cells lie in long rows, so there are
at least $\sqrt n/(2C)$ such rows. Group the rows into sets of at
most $j$ rows whose length sums are divisible by $j$, except for a
possible leftover set of fewer than $j$ rows. This is done by taking
two equal partial sums modulo $j$ among $j+1$ consecutive partial
sums, starting at zero, then continuing on the remaining rows.

At least $(\sqrt n/(2C)-j)/j$ of the divisible groups contain a
long row. Put $K=\lceil 2C^2D\rceil$. Form packets of $K$ such
groups, distributing the remaining divisible groups as evenly as
possible among the packets. Place the leftover set, if any, in the
first packet. For $n$ large there are at least $\sqrt n/(4CjK)$
packets and at most $C\sqrt n$ groups in total, so the number of
rows in each packet is bounded by a constant $B=B(C,j,T)$. The
corresponding partition $\sigma$ has size at least $K\sqrt n/(2C)$
and first part at most $C\sqrt n\le |\sigma|/D$. All packets except
the first have size divisible by $j$, and the first has size
congruent to $|\tau|$ modulo $j$. Apply Lemma~\ref{bp:bounded}
with perturbation $\tau$ for the first packet and empty perturbation
for the others. Take the union of the rows in the first two positions
and add the targets in the third.
\end{proof}
\section{Deleting rows and columns}\label{reduction}

We now return to self-conjugate partitions. Call
$\lambda=\lambda'\vdash n$ the source and $\mu\vdash n$ the target.
Put
\[
 d=d(\lambda),\quad s=\lambda_1-d,\qquad
 t=d(\mu),\qquad d^2\le n\le d^2+2ds.
\]
View the diagram of $\lambda$ as a symmetric zero-one matrix, allowing
zero padding. We call indices $1,\ldots,d$ inner and the remaining
$s$ indices outer. The inner square is full and the outer square empty.
After deleting any set of indices, meaning the corresponding rows and
columns, we still have a self-conjugate partition on dropping zero rows
and columns. Its Durfee size is exactly the number of surviving inner
indices.

\subsection{The target}
Li \cite[\S4]{Li} used the columns to the right and the rows below
the Durfee square to reduce questions on constituents of fixed
Durfee size in staircase squares to finitely many cases. We use the same
coordinates, but allow the Durfee size of the target to grow.

For $1\le i\le t$ let $u_i$ count the columns of height $i$
strictly to the right of the Durfee square of $\mu$, and let $v_i$
count the rows of length $i$ strictly below that square. Thus
\begin{equation}\label{mass}
  n=t^2+\sum_{i=1}^t i(u_i+v_i),\qquad
  H(\mu)=2t-1+\sum_{i=1}^t(u_i+v_i).
\end{equation}
Call the $2t$ numbers $iu_i,iv_i$ the masses of the corresponding
coordinates. Each is divisible by its index $i$. Subtracting $b$
from $u_i$ means writing $\mu=\mu_0+(b^i)$ with all other
coordinates of $\mu_0$ unchanged. This is possible whenever
$0\le b\le u_i$. In particular $t$ stays unchanged. For $v_i$ we
make the same operation after conjugating $\mu$. These operations
on different coordinates commute. The restriction to boxes outside
the square also applies at $i=t$.

\subsection{One step of the reduction}
Here and below a zero means a pair with $g(\lambda,\lambda,\mu)=0$.
We will pass from a zero to smaller zeros. The cost of a step
is the number of boxes deleted from the source.

\begin{lemma}\label{delete}
Fix positive integers $C,J$ and an integer $M>2C$.
There are positive constants $S,B,K$ with $S$ an integer multiple
of every integer from $1$ to $J$, such that the following holds for
all sufficiently large $d$ with $s\le Cd$. There is a deletion
reducing $d$ to $d-S$ and $n$ to $n-w$, where $0<w\le Kd$ and
$S\mid w$. If $s\ge B$, the deletion removes at least $MS$ outer
indices as well. If $s<B$, one may use any $S$ inner indices of
equal row length, deleting only these indices.
For a zero, any one target coordinate of index $i\le J$ and mass
at least $w$ can be reduced by $w$ in mass, giving a zero with
the smaller source.
\end{lemma}
\begin{proof}
Let $D_*$ bound all the constants $D$ in
Lemma~\ref{bp:bounded} for $2\le j\le J$, $L=T=0$, taking $D_*=1$
if $J=1$. Choose $S$ with the stated divisibilities and
$S\ge 2(C+1)D_*$. Take $B=MS^3$.

Suppose first that $s\ge B$. Select $S$ inner indices whose lengths
are equal modulo $S$, by pigeonhole. For every outer index record,
modulo $S$, both its row length and the number of its cells in
the selected inner columns. Select $MS$ outer indices with the same
pair of residues. There are at most $S^2$ possible pairs. If $s<B$,
there are at most $B+1$ distinct inner lengths, and we select just
$S$ inner indices of equal length.

Delete the selected rows first, and then the selected columns.
Let $\sigma$ be the partition of lengths of these rows and $\pi$ the
partition of heights of the deleted columns \emph{after} the row
deletion, ignoring zeros. By symmetry
\[
        |\pi|=|\sigma|-S^2-2e ,
\]
where $e$ counts cells from the selected outer rows in the selected
inner columns. The choice of residues gives $S\mid|\sigma|$ and
$S\mid e$. Thus $S\mid|\pi|$ as well. Both partitions have length
at most $(M+1)S$, first part at most $(C+1)d$, and size at least
$S(d-S)$ from the selected inner indices alone. In particular
$w=|\sigma|+|\pi|\le 2(M+1)S(C+1)d$. For $d$ sufficiently large,
Lemma~\ref{bp:bounded} gives, simultaneously for $1\le i\le J$,
\[
  g(\sigma,\sigma,((|\sigma|/i)^i))>0,\qquad
  g(\pi,\pi,((|\pi|/i)^i))>0 ,
\]
where the case $i=1$ uses $[s_{(m)}](s_\rho*s_\rho)=1$ for $\rho\vdash m$.
The independence of $D_*$ from the length bound $(M+1)S$ is
important here.

To reverse the deletion, first add back the columns by adding $\pi'$
componentwise to each smaller source. This is allowed since we can
conjugate both copies of $\pi$. Then take the union with the rows
of $\sigma$. Both operations add the targets componentwise. Thus positivity
for the smaller pair implies positivity for the original pair when
the mass removed is from $u_i$. Since both sources are self-conjugate,
applying $\omega$ in two positions allows the same inference for $v_i$. This proves
the claim by contraposition.
\end{proof}

Two features of the construction will be used repeatedly. While
$s\ge B$ the inequality $s\le Cd$ persists, as $M>C$. After at most
$s_{\rm initial}/(MS)$ such steps the number of outer indices is less
than $B$, and the Durfee size is still at least half its original
value. Thereafter $s$ never increases and $s\le Cd$ holds as long as
$d$ is sufficiently large.

The second feature is a choice of consecutive steps with known costs.
For $s<B$, take $LS$ inner indices of common length $d+a$, $0\le a<B$,
and remove them in $L$ successive groups of $S$, staying at sufficiently
large Durfee size. At step $r$, starting with $r=0$, each of the as yet
unremoved chosen rows has length $d+a-rS$, since the deleted columns
were inner. The costs are
\begin{equation}\label{costs}
                w_r=2S(d+a)-(2r+1)S^2,\qquad 0\le r<L .
\end{equation}
Each step can use either orientation of the target independently.
The source at the end and the list of costs are independent of these
choices.

\section{Proof of the universality theorem}\label{finish}

Fix a positive integer $C$. It suffices to treat $s\le Cd$,
which includes the hypothesis of Theorem~\ref{main} on increasing
$C$ if necessary. Lemma~\ref{lem:longrow} gives every asserted
vanishing once $d\ge6$. Suppose there are counterexamples with
$d\to\infty$. Thus each pair is a zero with either a nonsquare
source or a square source and $\mu\notin\cE_n$. Throughout the reduction, $d,s,t,n$
denote the current parameters. Pass to subsequences as needed.

\subsection{Unbounded target Durfee size}
Suppose first that $t\to\infty$. For a zero, Theorem~\ref{geom}
and $H(\lambda)\le2(C+1)d$ imply
\[
                H(\mu)>\delta n,\qquad
                \delta=2^{-128}/(4(C+1)^2).
\]
Fix $J$ with $1/(J+1)<\delta/4$. In \eqref{mass} the coordinates
with index greater than $J$ contribute at most $n/(J+1)$ to the
hook length. Since $t\le\sqrt n$, some coordinate of index at most
$J$ has mass at least $\delta n/(4J)$ for large $n$. This pays
the cost of Lemma~\ref{delete}, which is at most $Kd$.

Iterate, keeping $t$ fixed at its initial value during each run.
At every stage $n\ge t^2$ and $n\le(1+2C)d^2$ while $s\le Cd$.
Hence the construction cannot reach small $d$. More explicitly, once
$s<B$, the next value $d-S$ is at least $t/\sqrt{1+2C}-S$, which
ensures $s\le C(d-S)$ for the new source when $t$ is large.
All thresholds are uniform for this fixed $C,J$ and a fixed $M>2C$.
Each step produces a smaller zero, and it remains possible to take
another step. This contradicts strict decrease of the positive integer $d$.

\subsection{Bounded target Durfee size}
It remains to consider fixed $t$. Take $J=t$, fix an integer
$M>2C$, and choose $S,B,K$ anew from Lemma~\ref{delete}. Along a subsequence
each of the $2t$ masses is constant or tends to infinity. Among such
counterexample sequences for this $C,t$ minimize the number $p$ of
diverging masses. We have $p\ge1$.

If $p=1$, conjugate the target if necessary so the diverging
coordinate is $u_j$. The target is $(a^j)+\tau$ with $\tau$ fixed.
For $j=1$ use Lemma~\ref{lem:longrow}, since the tail is fixed,
and for $j\ge2$ use Lemma~\ref{bp:packinglemma}, since
$\lambda_1=\ell(\lambda)\le(C+1)\sqrt n$. These contradict the
choice of counterexamples.

Suppose $p\ge2$. Whenever $s\ge B$, use Lemma~\ref{delete} and
charge a largest mass, at least $(n-t^2)/(2t)$. This reduces $s$
below $B$ while keeping $d$ at least half its initial value. Any
coordinate used during this stage still has mass tending to infinity
after its last use, because each step costs $O(d)$ and a largest
mass is $\Omega_t(d^2)$. Bounded coordinates were untouched. We
still have $p$ diverging masses. In particular a square source cannot
have an exceptional target, since each such target has all but
one mass bounded by six. For $\tau[n]$ with $\tau\in\mathcal E$
this follows by inspection. The four hooks have only $v_1$
besides $u_1$, and the two remaining shapes have $t=2$ with
$u_2\le1$, $v_1=1$ and $v_2=0$. Conjugation exchanges $u$ and $v$.

Call the largest two masses $x\ge y$, fixing their coordinates on
a subsequence. If $x>2y$, remove groups of $S$ equal inner lengths
using only $x$, stopping as soon as $x\le 2y$. This is possible,
since while $x>2y$,
\[
       n\le t^2+x+(2t-1)y=O_t(x),\qquad w\le K\sqrt n=o(x).
\]
We still have $x\ge y$ at the stopping time. As $y\to\infty$ we
stay at unbounded Durfee size. Write $b$ for the source Durfee size
now. Thus
\begin{equation}\label{xy}
        \frac{b^2-t^2}{2t+1}\le y\le x,\qquad
        y\le (b^2+2Bb)/2 .
\end{equation}

\subsection{Removing one diverging coordinate}
The cost of a single step has order $b$. To reduce a mass to bounded
size we need much finer control. Fix
\[
                    \eta=\frac{1}{10^4(B+1)(t+1)} .
\]
First use ordinary steps on $y$ until its remaining value $Y$ first
satisfies $Y\le\eta b^2$. Each step costs at most $Kb$, so
$Y\ge\eta b^2/2$ for large $b$. Denote the new source Durfee size
by $d$. Since $y$ was at most half the size, at least $b^2/2$
cells remain throughout, and $d^2+2Bd\ge b^2/2$ implies $d\ge b/2$
for large $b$. At least $d/(B+1)$ inner indices have one common
length $d+a$. Take
\[
                   L=\left\lfloor\frac{2Y}{Sd}\right\rfloor .
\]
Here $L$ grows linearly in $b$, and
$LS/d\le 2Y/d^2\le8\eta<1/(B+1)$. We can therefore take the $L$
steps of \eqref{costs}. Their total cost is
\[
                  W=LS(2d+2a-LS).
\]
Since $(LS)^2\le16\eta Y$ and $0\le a<B$, we have
$(4-16\eta)Y-2Sd\le W\le4Y(1+B/d)$. Thus
$3Y\le W\le 5Y<x$ for large $b$ by \eqref{xy}. Throughout these steps the
source Durfee size is at least $d-LS$, which tends to infinity.

We claim that a subset of these steps has cost between
$Y-16-2S^2$ and $Y-16$. Put $\bar w=W/L$ and choose $k$ nearest
to $(Y-16)/\bar w$. Then $L/6\le k\le L/2$ for large $b$.
The sums of $k$ terms of \eqref{costs} form an arithmetic
progression of difference $2S^2$ with endpoints
\[
             k\bar w-S^2k(L-k),\qquad
             k\bar w+S^2k(L-k).
\]
Indeed the sums of $k$ distinct indices from $0,\ldots,L-1$
fill their entire integer interval. Starting at $0,\ldots,k-1$,
move the rightmost index to $L-1$ in unit steps, then the next
to $L-2$, and so on. The distance from $Y-16$ to $k\bar w$ is
$O(b)$, whereas the half-length of the interval is $\Omega(b^2)$.
Rounding down in the progression proves the claim. We need only
a bounded remainder, so there is no congruence condition on $Y-16$.

Let $U$ be the sum of the selected costs. Charge these steps to
$Y$ and the others to $x$. Each cost is divisible by the index of
the coordinate used. Make the deletions in their original order.
At each step the remaining mass of the chosen coordinate is at
least the sum of the costs still assigned to it, including the
present one. Thus Lemma~\ref{delete} applies at every step.
The two resulting masses satisfy
\[
 \begin{aligned}
     16&\le Y-U\le16+2S^2,\\
     x-(W-U)&\ge x-W
       \ge\left(\frac{1}{2t+1}-5\eta\right)b^2-O_t(1).
 \end{aligned}
\]
The second mass still diverges, and all other coordinates are unchanged.
The two masses of size at least $16$ exclude the exceptional targets
even if the source has become a square. Passing to a subsequence
fixes $Y-U$. We have obtained counterexamples with $p-1$ diverging
masses and unbounded source Durfee size, a contradiction.
This proves Theorem~\ref{main}. \hfill$\square$

\section{The Durfee threshold and small examples}\label{threshold}

\subsection{Hook excess}
Recall that $\epsilon_a(\lambda)$ counts the cells of $\lambda$
outside the first $a$ rows and the first $a$ columns. We give a
proof of the hook-excess inequalities of Puentes by specializing
Schur functions to signed alphabets.
The case $a=b=1$ for two hook sources is the classical restriction
on the constituents of the product of two hooks, see
\cite{Remmel,Rosas}. The general containment for products of
partitions in hooks is due to Berele and Regev \cite{BR}.

\begin{proposition}[Puentes {\cite[Theorems~1.1 and~6.3]{Hook}}]
\label{obstruction}
Let $\lambda,\rho,\mu\vdash n$. If $g(\lambda,\rho,\mu)>0$, then
\[
         \epsilon_{2ab}(\mu)\le
                 \epsilon_a(\lambda)+\epsilon_b(\rho)
                  \qquad(a,b\ge1).
\]
In particular, if $\Phi(\lambda)=\mathcal P_n$ then
$2(n-H(\lambda))\ge R(n)$.
\end{proposition}

\begin{proof}
A signed alphabet $A$ with $a$ ordinary and $a$ odd letters has
$p_i[A]=\sum_{l=1}^a x_l^i+(-1)^{i-1}\sum_{l=1}^a y_l^i$.
For an alphabet $U$ with at least $n$ ordinary letters we have
\[
       \operatorname{ord}_t s_\lambda[A+tU]=\epsilon_a(\lambda).
\]
Indeed, in the skew Schur expansion the subdiagram filled from $A$
is obtained by adding $a$ horizontal strips and then $a$ vertical
strips, by Pieri and $\omega$. Its rows below the first $a$ have
length at most $a$. The largest such subdiagram is attained by
taking the first $a$ rows and then the first $a$ columns below them,
one at a time. The remaining skew Schur function is nonzero on
$U$. All terms have nonnegative coefficients. The same argument
gives the lower bound on the order if the remaining letters are
ordinary or odd and each carries a positive power of $t$.

Let $B$ have $b$ letters of each kind, and let $V$ be another
large ordinary alphabet. By \eqref{kronschur},
\[
 s_\mu[(A+tU)(B+tV)]
    =\sum_{\alpha,\beta\vdash n}g(\alpha,\beta,\mu)
                   s_\alpha[A+tU]s_\beta[B+tV].
\]
The alphabet $AB$ has $2ab$ letters of each kind. Thus the order
on the left is at least $\epsilon_{2ab}(\mu)$. The summand for
$(\lambda,\rho)$ bounds it above by
$\epsilon_a(\lambda)+\epsilon_b(\rho)$, since there is no cancellation.
For the last assertion take $\rho=\lambda$, $a=b=1$ and maximize
over $\mu$.
\end{proof}

\begin{example}\label{smallcounter}
Let $\lambda=(22,22,2^{20})$ and $\mu=(12,9^8)$, both of size
$84$. Then $\lambda$ is a self-conjugate nonsquare and
\[
       2\epsilon_1(\lambda)=2(84-43)=82\ge R(84),
\]
since at least two cells of every partition of $84$ belong to
its first two rows or columns. However, $\epsilon_2(\lambda)=0$
and $\epsilon_8(\mu)=1$. Taking $a=b=2$ in
Proposition~\ref{obstruction} gives $g(\lambda,\lambda,\mu)=0$.
This disproves \cite[Conjecture~10.1]{Hook}.
\end{example}

One might ask whether imposing all the inequalities in
Proposition~\ref{obstruction} suffices. In fact, once the Durfee
square contains at least half the cells, all these inequalities
hold for every target.

\begin{lemma}\label{allhooks}
Let $\lambda\vdash n$ with $d=d(\lambda)\ge\sqrt{n/2}$.
For all $\mu\vdash n$ and all $a,b\ge1$ we have
$\epsilon_{2ab}(\mu)\le\epsilon_a(\lambda)+\epsilon_b(\lambda)$.
\end{lemma}
\begin{proof}
For $q\ge1$ we have $\sqrt{\epsilon_q(\mu)}\le(\sqrt n-q)_+$.
Indeed, if the diagram remaining after removal of the first $q$
rows and columns has $v>0$ cells, $r$ rows and $s$ columns, then
\[
        n\ge v+q(r+s)+q^2\ge(\sqrt v+q)^2 .
\]
On the other hand, $\epsilon_a(\lambda)\ge(d-a)_+^2$, and similarly
for $b$. Thus
\[
 \sqrt{\epsilon_a(\lambda)+\epsilon_b(\lambda)}
    \ge\frac{(d-a)_++(d-b)_+}{\sqrt2}
    \ge\sqrt n-\frac{a+b}{\sqrt2}\ge\sqrt n-2ab ,
\]
which proves the lemma.
\end{proof}

\subsection{A missing constituent with nearly equal parts}\label{missing}
The first-row theorem of Dvir \cite[Theorem~1.6]{Dvir} and
Clausen--Meier \cite[Theorem~1.1]{CM} states that the largest
first part of a constituent of $[\lambda]\otimes[\mu]$ is
$|\lambda\cap\mu|$. By symmetry of the Kronecker coefficients,
\begin{equation}\label{inter}
    \mu\in\Phi(\lambda)\quad\Longrightarrow\quad
    \lambda_1\le|\lambda\cap\mu|=\sum_i\min\{\lambda_i,\mu_i\}.
\end{equation}
For completeness, the inequality follows directly from branching.
Put $L=\lambda_1$. If $[\lambda]$ occurs in $[\lambda]\otimes[\mu]$,
then the restriction of the latter to $\sym_L$ has a fixed vector,
since $(L)\subseteq\lambda$. As irreducible characters of $\sym_L$
are real valued, the two factors must have a common irreducible
constituent upon restriction. Its diagram has $L$ cells and is
contained in both $\lambda$ and $\mu$.

\begin{proof}[Proof of Theorem~\ref{durfeethm}]
Put $x=n^{1/4}\ge4$. Take $d$ maximal with $d\equiv n\pmod2$
and $d\le(x-1)^2$. Put
\begin{equation}\label{longarms}
       L=d+\frac{n-d^2}{2},\qquad
       \lambda=(L,d^{d-1},1^{L-d}).
\end{equation}
Thus $\lambda$ is obtained by extending the first row and the
first column of $(d^d)$ by the same number of cells. It is a
self-conjugate nonsquare of size $n$ and Durfee size $d$.

Let $j=\lceil x\rceil$ and let $\mu$ have $j$ parts differing
by at most one. Since $d>(x-1)^2-2\ge j$, we have
\[
        |\lambda\cap\mu|\le\lceil n/j\rceil+(j-1)d .
\]
As $z+(n-z^2)/2$ decreases for $z\ge1$, substitution of
$(x-1)^2$ gives $L\ge 2x^3-2x^2+1/2$. On the other hand,
$d\le(x-1)^2\le x^3/j$ since $j\le x+1$. Hence
\[
 \begin{aligned}
    n/j+(j-1)d
       &=x^3+(x-1)d+(j-x)(d-x^3/j)\\
       &\le x^3+(x-1)^3=2x^3-3x^2+3x-1 .
 \end{aligned}
\]
The two bounds differ by $x^2-3x+3/2>1$, so
$|\lambda\cap\mu|<L$ even after rounding. By \eqref{inter} we
have $\mu\notin\Phi(\lambda)$. This proves
$k_*(n)\ge d+1>x^2-2x$. The upper bound follows from
$d(\lambda)\le\sqrt n$.

Finally, $\epsilon_1(\lambda)=(d-1)^2$. For $x\ge8$,
\[
      d-1>x^2-2x-2\ge \frac{23}{32}x^2>\frac{x^2}{\sqrt2}.
\]
Thus $2\epsilon_1(\lambda)>n$, as desired.
\end{proof}

In particular, by Lemma~\ref{allhooks}, for every $n\ge4096$
the source in \eqref{longarms} satisfies all the hook-excess
inequalities for every target. For example, when $n=4096$,
\[
       \lambda=(944,48^{47},1^{896}),\qquad \mu=(512^8).
\]
Here $2\epsilon_1(\lambda)=4418$, but
$|\lambda\cap\mu|=512+7\cdot48=848<944$.

\subsection{Optimizing the intersection bound}
The example in the proof of Theorem~\ref{durfeethm} is extremal
for \eqref{inter} in the following sense.

\begin{proposition}\label{optimalinter}
Let $d\ge2$ with $n/2\le d^2<n$ and $d\equiv n\pmod2$. Put
\[
 L=d+\frac{n-d^2}{2},\qquad
 M=\min_{1\le j\le d}\big\{\lceil n/j\rceil+(j-1)d\big\}.
\]
Then
\[
 \min_{\substack{\lambda=\lambda'\vdash n,\ d(\lambda)=d\\ \mu\vdash n}}
       \big(|\lambda\cap\mu|-\lambda_1\big)=\min\{0,M-L\}.
\]
\end{proposition}
\begin{proof}
Take $\lambda$ as in \eqref{longarms}. For $\mu=(n)$ the
difference is zero. A partition of $n$ into $j$ nearly equal parts for a
minimizing $j$ gives at most $M-L$.

Conversely, for any such $\lambda$ we have $\lambda_1\le L$
by \eqref{area}, and $L\le d^2$ since $n\le2d^2$ and $d\ge2$.
Suppose $I=|\lambda\cap\mu|<\lambda_1$. Both $\mu_1$ and
$\ell(\mu)$ are then less than $\lambda_1$, and $\mu$ cannot
contain $(d^d)$. Let $c=|\mu\cap(d^d)|$ and put
\[
 u=(\mu_1-d)_+,\qquad v=(\mu'_1-d)_+,\qquad
 h=\max\{\mu_{d+1},\mu'_{d+1}\}.
\]
Since $n>d^2$ and $\mu$ misses a cell of $(d^d)$, we have
$1\le h\le d$. The part of $\mu$ inside the square contains
$h$ full rows or $h$ full columns, so $c\ge hd$. To the right
of the square each of the $u$ columns has at most $h$ cells.
Below it each of the $v$ rows has at most $h$ cells. As the
first row and column of $\mu$ are contained in $\lambda$, we
also have $I\ge c+u+v$. Therefore
\[
       n\le c+h(u+v)\le hI-(h-1)c\le hI-h(h-1)d .
\]
This gives $I\ge\lceil n/h\rceil+(h-1)d\ge M$.
\end{proof}

Let $k_{\cap}(n)$ be defined as $k_*(n)$ with universality
replaced by $\lambda_1\le|\lambda\cap\mu|$ for all $\mu\vdash n$.
Thus $k_{\cap}(n)\le k_*(n)$. The construction in the proof of
Theorem~\ref{durfeethm} gives the same lower bound for $k_{\cap}(n)$.
For the upper bound, $M\ge2\sqrt{nd}-d$ by the arithmetic-geometric
mean inequality. This is at least $L$ if
$(\sqrt n-2\sqrt d)^2\le d^2$, or equivalently
$d\ge\sqrt n+2-2\sqrt{\sqrt n+1}$. For large $n$ this implies
$d^2\ge n/2$. By Proposition~\ref{optimalinter}, for all
sufficiently large $n$,
\begin{equation}\label{capbounds}
  \sqrt n-2n^{1/4}< k_{\cap}(n)
    \le\left\lceil\sqrt n+2-2\sqrt{\sqrt n+1}\right\rceil .
\end{equation}
Thus $k_{\cap}(n)=\sqrt n-2n^{1/4}+O(1)$. Only the lower bound
in \eqref{capbounds} carries over to $k_*(n)$.

\subsection{Small degrees}
For earlier computations through size $20$ see
\cite[discussion preceding Conjecture~5.5]{PanovaEarlier}.
Puentes reports a complete check of the proposed criterion
through size $27$ and certified failures in degrees $28$ through
$42$ \cite[p.~15]{Hook}. We give independent counts of the zeros.

For illustration, take $\lambda=(11,3,3,1^8)$ and $\mu=(5^5)$.
Both are self-conjugate partitions of $25$. Here $n-H(\lambda)=4$,
whereas $\mu$ has nine cells outside its first two rows and columns.
Proposition~\ref{obstruction} gives $g(\lambda,\lambda,\mu)=0$.

We evaluated \eqref{charsum} using the Murnaghan--Nakayama rule
\cite{Sag}, removing border strips of the prescribed lengths
with sign $(-1)^{h-1}$ for a strip occupying $h$ rows.
For $1\le n\le25$ there are $103$ self-conjugate sources and
$80\,347$ pairs of such a source with an arbitrary target of its size.
The computation gives $83$ universal sources. The only nonsquare
source with $d\ge3$ in this range that fails universality is the
one just displayed, and its only missing target is $(5^5)$. The
squares of sides $3,4,5$ miss $13,24,14$ targets respectively.
As checks we used the dimension identity
$\sum_\mu f^\mu g(\lambda,\lambda,\mu)=(f^\lambda)^2$
and the conclusions of Lemma~\ref{lem:longrow} throughout this range.
The following counts include both members of each pair of
distinct conjugate targets. A zero is one source--target pair
of multiplicity zero.
\begin{center}
\small
\begin{tabular}{@{}crrrr@{}}
\toprule
Degree & Sources & Universal sources & Pairs & Zeros\\
\midrule
$1$--$5$   & 4 & 3 & 16 & 2\\
$6$--$10$  & 8 & 6 & 214 & 14\\
$11$--$15$ & 15 & 12 & $1\,755$ & 72\\
$16$--$20$ & 28 & 22 & $11\,894$ & 507\\
$21$--$25$ & 48 & 40 & $66\,468$ & $3\,390$\\
\midrule
Total & 103 & 83 & $80\,347$ & $3\,985$\\
\bottomrule
\end{tabular}
\end{center}
We also checked the
determinant ratios and permutation test in Lemma~\ref{alt:separate}
for $5\le R\le8$ and $2\le j\le R-2$ using exact arithmetic.
Neither computation is used in the proof.

\subsection{An open problem}
By Corollary~\ref{bp} and Theorem~\ref{durfeethm},
\[
      \sqrt n-k_*(n)\longrightarrow\infty,\qquad
      \sqrt n-k_*(n)<2n^{1/4}\quad\text{for large }n .
\]
For the examples in \eqref{longarms} used in the proof of
Theorem~\ref{durfeethm}, $\lambda_1/d\sim2n^{1/4}$.
In this range Theorem~\ref{geom} no longer forces a missing
target to have a row or column of linear length, as needed to
choose a fixed $J$ in Section~\ref{finish}. In view of
\eqref{capbounds} we ask the following.

\smallskip
\noindent\textit{Question.} Is there a constant $c>0$ such that
$k_*(n)\le\sqrt n-cn^{1/4}$ for all sufficiently large $n$?
More precisely, does $(\sqrt n-k_*(n))/n^{1/4}\to2$?

\end{document}